\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage{booktabs,tabularx,xltabular}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Some results on periodic\textendash antiperiodic domain walls in Edwards\textendash Anderson ground states},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards\textendash Anderson spin glass, ground states, domain walls, periodic and antiperiodic boundary conditions, metastates, variance bounds, half-plane}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Cmu}{C_\mu}
\newcommand{\AP}{\mathrm{AP}}
\newcommand{\Pe}{\mathrm{P}}
\newcommand{\tS}{\widetilde\Sigma}
\newcommand{\cG}{\mathcal G}
\newcommand{\cW}{\mathcal W}
\newcommand{\cA}{\mathcal A}
\newcommand{\fD}{\mathfrak D}
\newcommand{\fh}{\mathfrak h}
\newcommand{\Qb}{\mathbb Q}
\newcommand{\Dext}{\Delta E^{\mathrm{ext}}}
\newcommand{\Hh}{\mathbb H}

\title{Some results on periodic--antiperiodic domain walls\\ in Edwards--Anderson ground states}
\author{Yan Ru Pei\\[0.3em]\small Independent researcher\\\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}\quad ORCID~\href{https://orcid.org/0000-0002-6999-3691}{0000-0002-6999-3691}}
\date{December 2026\\[0.3em]\small Revised version of \href{https://doi.org/10.5281/zenodo.24145086}{doi:10.5281/zenodo.24145086}}

\begin{document}
\maketitle

\begin{abstract}
We collect results on the relative domain wall between the periodic and the antiperiodic ground states of the Edwards--Anderson spin glass.
In the first part we work on the $d$-dimensional torus of side $L$ with i.i.d.\ couplings whose law $\mu$ is symmetric, has no atoms and has a finite Poincar\'e constant $\Cmu$.
The difference $D_L$ of the two ground-state energies satisfies $\Var D_L\le 4\Cmu\,\rho_L\,L^{d-1}$, where $\rho_L\ge 1/L$ is the probability that a fixed edge in the twisted direction lies on the wall.
This sharpens, by the factor $\rho_L$, the bound $\Var D_L\le 4\Var(\mu)L^{d-1}$ of Wang, Zhu and Chueng, which rests on the same antisymmetry, at the price of the Poincar\'e constant $\Cmu\ge\Var(\mu)$ (equal for Gaussian couplings), which cannot be replaced by $\Var(\mu)$.
Consequently, if $\Var D_L\ge cL^{d-1}$ along a subsequence, a translation-invariant joint limit of the two ground states charges pairs that are incongruent in the sense of Newman and Stein; in contrapositive form, if in every such limit a fixed edge in the twisted direction lies on the wall with probability zero, then $\Var D_L=o(L^{d-1})$.
For Gaussian couplings we bound the Ornstein--Uhlenbeck correlations of the gradient of $D_L$, a signed field carried by the wall, and we prove a positive-temperature version of the variance bound.
In the second part we consider the half-plane $\Z\times\Z_+$ with i.i.d.\ symmetric atomless couplings of full support on $\R$. Arguin, Damron, Newman and Stein proved that periodic side boundary conditions select a single ground-state pair.
We show that the same pair is selected by antiperiodic sides and by either side identification with any prescribed top. With free sides we obtain selection after averaging over horizontal translates. These are half-plane versions of remarks of Newman and Stein for the full plane.
As a corollary, the periodic--antiperiodic wall in their boxes crosses every row an odd number of times, yet, at every fixed height, it leaves each fixed window with probability tending to one and meets the row in $o(n)$ edges in expectation.
\end{abstract}

\section{Introduction}\label{sec:intro}

The Edwards--Anderson (EA) model \cite{EA75} on a graph assigns to each spin configuration $\sigma\in\{-1,+1\}^V$ the energy $-\sum_{\langle x,y\rangle}J_{xy}\sigma_x\sigma_y$, with independent random couplings $J_{xy}$ of both signs.
A classical probe of the low-temperature phase is the effect of a twist: on a torus, reverse the signs of the couplings across one hyperplane (antiperiodic instead of periodic boundary conditions in one direction) and compare the two ground states.
Their relative domain wall, the set of edges satisfied in exactly one of them, separates regions where the two ground states agree from regions where they disagree, and the energy difference $D_L$ measures its stiffness; in the droplet theory one expects $|D_L|$ to grow like $L^\theta$ with a stiffness exponent $\theta$ \cite{FH88}.
Rigorous information is scarce.
The variance bound $\Var D_L\le\mathrm{const}\cdot L^{d-1}$ is due to Aizenman and Fisher and, independently, to Newman and Stein (both unpublished; see the account in \cite[\S4.2, Thm.~1, p.~9]{Ste14} and \cite[Thm.~5.1, p.~19]{ANS19}).
For Gaussian couplings at positive temperature, Contucci, Giardin\`a and Giberti bounded the variance of the change of the free energy under the flip of the couplings inside a subvolume $\Lambda'$ by a constant times $|\Lambda'|$ \cite[Lemma~2, eq.~(4.39)]{CGG09}, and expressed this variance exactly through overlaps along a circular interpolation \cite[eq.~(5.66)]{CGG09}.
Wang, Zhu and Chueng proved the bound for symmetric couplings with the explicit constant $4\Var(\mu)$, uniform in the temperature and valid also for ground states \cite[Thm.~3, p.~5]{WZC26}.
In the half-plane $\Z\times\Z_+$, Arguin, Damron, Newman and Stein (ADNS) proved that periodic side boundary conditions give a limiting joint law in which the couplings determine a single ground-state pair almost surely \cite{ADNS10}.

This note collects two groups of results about the periodic--antiperiodic wall.
In Part~I (on the torus) we sharpen the variance bound by the probability that the wall passes through a fixed edge, at the price of a Poincar\'e constant in place of the variance, and draw consequences for metastates, for Ornstein--Uhlenbeck correlations and for positive temperature.
In Part~II (in the half-plane, with full support as in (L)) we show that the ADNS ground-state pair is also selected by antiperiodic sides and by either side identification with a prescribed top. For free sides and more general boundary terms we average over horizontal translates.
The main new consequence (Corollary~\ref{cor:hpE}) is that the periodic--antiperiodic wall in ADNS boxes crosses every row an odd number of times, yet escapes every fixed window near the free boundary in probability.
All main results are stated in this introduction; Sections~\ref{sec:prelim}--\ref{sec:proofD} prove those of Part~I and Sections~\ref{sec:hp-setting}--\ref{sec:windows} those of Part~II.

\subsection{Part I: the wall on the torus}\label{sec:intro-torus}

Fix $d\ge1$ and $L\ge3$, let $T_L=(\Z/L\Z)^d$ and let $E_L$ be its set of nearest-neighbour edges; an edge $\langle x,x+e_i\rangle$ has \emph{direction} $i$.
The couplings $J=(J_e)_{e\in E_L}$ are i.i.d.\ with law $\mu$, assumed symmetric ($J_e\overset{d}{=}-J_e$) and without atoms.
For $\sigma\in\{\pm1\}^{T_L}$ and $e=\langle x,y\rangle$ write $\sigma_e=\sigma_x\sigma_y$.
The \emph{periodic} Hamiltonian is $H_\Pe(\sigma)=-\sum_{e}J_e\sigma_e$.
For $a\in\Z/L\Z$ the \emph{seam} $S_a=\{\langle x,x+e_1\rangle:x_1=a\}$ consists of $L^{d-1}$ direction-$1$ edges, and the \emph{antiperiodic} Hamiltonian is $H_\AP(\sigma)=-\sum_e J^\AP_e\sigma_e$ with $J^\AP_e=-J_e$ for $e\in S_a$ and $J^\AP_e=J_e$ otherwise.
Let $E_\Pe=\min H_\Pe$, $E_\AP=\min H_\AP$ and
\[
D=D_L:=E_\Pe-E_\AP .
\]
Almost surely each of $H_\Pe$, $H_\AP$ has a unique minimiser up to a global spin flip (Lemma~\ref{lem:unique}), denoted $\sigma^\Pe$, $\sigma^\AP$.
The \emph{satisfaction patterns} are $s^\Pe_e=\sgn(J_e\sigma^\Pe_e)$ and $s^\AP_e=\sgn(J^\AP_e\sigma^\AP_e)$, and the \emph{wall} is
\[
W:=\{e\in E_L:\ s^\Pe_e\neq s^\AP_e\},
\]
the set of edges satisfied in exactly one of the two ground states, each scored against its own couplings.
We write $W^{(1)}$ for the set of direction-$1$ edges of $W$ and $\rho_L:=\Pp(e_0\in W)$ for a direction-$1$ edge $e_0$; neither $D$ nor $W$ depends on the seam position $a$, and $\rho_L$ does not depend on $e_0$ (Lemma~\ref{lem:gauge}).

The \emph{Poincar\'e constant} $\Cmu\in[0,\infty]$ is the smallest constant such that
\begin{equation}\label{eq:poincare}
\Var_\mu(g)\le \Cmu\int g'(t)^2\,\mu(dt)
\end{equation}
for every Lipschitz function $g:\R\to\R$ that is affine on each connected component of the complement of a locally finite set (on which $g'$ is then defined $\mu$-almost everywhere, since $\mu$ has no atoms).
Taking $g(t)=t$ shows $\Var(\mu)\le\Cmu$; for the Gaussian law $N(0,\lambda)$, $\Cmu=\lambda$ (Lemma~\ref{lem:poincare}).
Since every function in this class is Lipschitz, $\Cmu$ is at most any constant for which \eqref{eq:poincare} holds for all Lipschitz $g$.
Except in the last sentence of Theorem~\ref{thm:A}, we assume $\Cmu<\infty$ throughout Part~I.

\begin{theorem}[Wall-crossing variance bound]\label{thm:A}
For every $L\ge3$ and every seam position $a$,
\begin{equation}\label{eq:main}
\Var D_L\ \le\ 4\Cmu\,\E|W\cap S_a|\ =\ \frac{4\Cmu}{L}\,\E|W^{(1)}|\ =\ 4\Cmu\,\rho_L\,L^{d-1}.
\end{equation}
The wall $W$ does not depend on $a$, every direction-$1$ winding cycle of $T_L$ contains an odd number of edges of $W$, and consequently $\rho_L\ge 1/L$.
The constant $\Cmu$ in \eqref{eq:main} cannot be replaced by $\Var(\mu)$: for $d=1$ and $\mu$ the uniform law on $[-2,-1]\cup[1,2]$ (for which $\Var(\mu)=7/3$ and $\Cmu=\infty$), $\Var D_L\ge4>28/(3L)=4\Var(\mu)\,\E|W\cap S_a|$ for every $L\ge3$.
\end{theorem}

Wang, Zhu and Chueng \cite[Thm.~3, p.~5]{WZC26} proved $\Var D_L\le 4\Var(\mu)\,|S_a|=4\Var(\mu)L^{d-1}$ for a seam of independent symmetric couplings, at every temperature and for ground states.
Their proof \cite[\S7.1, eqs.~(68)--(71), p.~14]{WZC26} uses the antisymmetry of $D$ in the seam couplings, which kills the conditional mean given the other couplings, and the conditional Efron--Stein inequality together with the bound $|D(y)-D(y')|\le2|y_e-y'_e|$ for seam configurations $y,y'$ that differ only at $e$; the same antisymmetry drives the martingale argument sketched in \cite[pp.~9--10]{Ste14}.
Theorem~\ref{thm:A} uses the same antisymmetry; the new point is to keep the information that the derivative of $D$ in a coupling vanishes off the wall (Lemma~\ref{lem:derivative}), which yields the factor $\rho_L\le1$.
The device of bounding a variance through the indicator that a variable lies on the optimiser goes back to Kesten's variance bound for first-passage percolation \cite{Kes93}.
The price is the Poincar\'e constant $\Cmu$ in place of $\Var(\mu)$, and the example in Theorem~\ref{thm:A} shows that the price is genuine; for Gaussian couplings the two constants coincide.
We are not aware of the form \eqref{eq:main} in the literature.
In particular, if $\E|W^{(1)}|\le CL^{d_s}$ for some $d_s<d$, then \eqref{eq:main} gives $\Var D_L\le4C\Cmu L^{d_s-1}$.
Heuristically a wall of fractal dimension $d_s$ has $\E|W^{(1)}|$ of order $L^{d_s}$; this identification is not proved, since a fractal dimension describes a typical wall while \eqref{eq:main} involves the mean.

To state the second result, let $\pi:\Z^d\to T_L$ be the reduction modulo $L$, extended to edges, and for a function $f$ on $E_L$ let $f^{(L)}=f\circ\pi$ be its $L$-periodic lift to the edge set $E(\Z^d)$.
Let $\Qb_L$ be the law of $(J^{(L)},(s^\Pe)^{(L)},(s^\AP)^{(L)})$ on $\R^{E(\Z^d)}\times\{\pm1\}^{E(\Z^d)}\times\{\pm1\}^{E(\Z^d)}$ with the product topology; we write $(J,s,s')$ for the coordinates.
A configuration $\sigma\in\{\pm1\}^{\Z^d}$ is an \emph{infinite-volume ground state} for $J$ if $\sum_{e\in\partial A}J_e\sigma_e\ge0$ for every finite $A\subset\Z^d$, where $\partial A$ is the set of edges with exactly one endpoint in $A$ \cite[eq.~(9), p.~8]{NS01}.

\begin{theorem}[Saturation forces incongruence]\label{thm:B}
Let $c:=\limsup_{L\to\infty}\Var D_L/(4\Cmu L^{d-1})$.
If $c>0$, there are $L_k\to\infty$ such that $\Qb_{L_k}$ converges weakly to a probability measure $\Qb$ with the following properties.
\begin{enumerate}[label=(\alph*),nosep]
\item $\Qb$ is invariant under the translations of $\Z^d$, and its $J$-marginal is $\mu^{\otimes E(\Z^d)}$.
\item $\Qb$-almost surely, $s$ and $s'$ are the satisfaction patterns of two infinite-volume ground states of the same $J$: $s_e=\sgn(J_e\sigma_e)$ and $s'_e=\sgn(J_e\sigma'_e)$ for all $e$, for some infinite-volume ground states $\sigma,\sigma'$ of $J$.
\item $\Qb$-almost surely the direction-$1$ density
\[
\delta_1:=\lim_{n\to\infty}n^{-d}\sum_{x\in\{0,\dots,n-1\}^d}\1\{s_{\langle x,x+e_1\rangle}\neq s'_{\langle x,x+e_1\rangle}\}
\]
exists, and $\Qb(\delta_1\ge c/2)\ge c/2$.
\end{enumerate}
Consequently, for a set of $J$ of positive probability, the conditional law $\kappa_J$ of $(s,s')$ given $J$, which is a coupling of subsequential periodic and antiperiodic metastates in the joint-law sense of Aizenman and Wehr \cite{AW90}, gives positive mass to pairs of ground states that are incongruent in the sense of Newman and Stein \cite[p.~9]{NS01}: the set of edges satisfied in exactly one of them has a well-defined nonvanishing density.
In contrapositive form: if every subsequential weak limit $\Qb$ of $(\Qb_L)$ satisfies $\Qb(s_{e_0}\neq s'_{e_0})=0$ for a direction-$1$ edge $e_0$, then $\Var D_L=o(L^{d-1})$.
\end{theorem}

Fisher and Huse derived $2\theta\le d-1$ heuristically \cite{FH88}, and \cite[Thm.~1, p.~9]{Ste14} is its rigorous counterpart.
The bound is not expected to be saturated \cite[\S1]{CGG09}, and in the scenarios surveyed in \cite[\S4.2, p.~9]{Ste14}, $\theta=0$ (replica symmetry breaking) or $0<\theta<(d-1)/2$ (chaotic pairs).
The hypothesis $c>0$ is therefore expected to fail.
The contrapositive is thus the substantive form of Theorem~\ref{thm:B}: to prove $\Var D_L=o(L^{d-1})$ it suffices to show that in every subsequential limit $\Qb$ a fixed direction-$1$ edge lies on the wall with probability zero.
Theorem~\ref{thm:B} gives a \emph{coupling} of the two metastates, not independent draws from them.
Propositions~1--3 of \cite{NS01} assume independent draws \cite[p.~10]{NS01}, so they do not apply to it directly; of their proofs only the ergodic step in the proof of Proposition~1 carries over, and Step~5 of Section~\ref{sec:proofB} uses only that step.

\begin{theorem}[Ornstein--Uhlenbeck correlations of the wall field]\label{thm:C}
Let $\mu=N(0,1)$, let $J'$ be an independent copy of $J$, and let $J_T:=e^{-T}J+\sqrt{1-e^{-2T}}\,J'$ for $T\ge0$, so that every coupling is perturbed.
Let $\Delta(J):=-\nabla D(J)\in\R^{E_L}$, which exists almost surely; by Lemma~\ref{lem:derivative}, $\Delta_e=2\sigma^\Pe_e\1\{e\in W\}$, which off the seam equals $\sigma^\Pe_e-\sigma^\AP_e$.
Let $\mathcal H(T):=\E\langle\Delta(J),\Delta(J_T)\rangle$.
Then $\mathcal H$ is completely monotone, $\mathcal H(0)=\E|\Delta(J)|^2=4\E|W|$, and
\begin{equation}\label{eq:varformula}
\Var D=\int_0^\infty e^{-t}\mathcal H(t)\,dt .
\end{equation}
For every $T>0$,
\begin{gather}
0\ \le\ \mathcal H(T)\ \le\ \frac{\Var D}{1-e^{-T}}\ \le\ \frac{4\,\E|W^{(1)}|}{L(1-e^{-T})},\label{eq:C1}\\
\frac{\E\langle\Delta(J),\Delta(J_T)\rangle}{\E|\Delta(J)|^2}\ \le\ \frac{1}{L(1-e^{-T})}.\label{eq:C2}
\end{gather}
Conversely, with $v:=\Var D/(4\E|W|)\in(0,1/L]$, for every $T\ge0$,
\begin{equation}\label{eq:C3}
\E\langle\Delta(J),\Delta(J_T)\rangle\ \ge\ \tfrac12\,\Var D\;e^{-T(2-v)/v}.
\end{equation}
\end{theorem}

Formula \eqref{eq:varformula} is the analogue for $D$ of Chatterjee's variance formula for Gaussian free energies \cite[Thm.~3.8, p.~25]{Cha09}, and \eqref{eq:C3} is the analogue of his ``no chaos without superconcentration'' bound \cite[Thm.~3.10, pp.~26--27]{Cha09}, proved here with his Lemma~3.9; Arguin, Newman and Stein \cite[Lemmas~3.1--3.2, pp.~14--15]{ANS19} use the same Ornstein--Uhlenbeck formula for differences of ground-state energies restricted to a box.
Theorem~\ref{thm:C} is a statement about the signed field $\Delta$: it does not show that $W(J_T)\cap W(J)$ is small, since the decorrelation in \eqref{eq:C2} may come from $\sigma^\Pe$ changing sign on the wall.

At positive temperature $1/\beta$ let $F_H=-\beta^{-1}\log\sum_\sigma e^{-\beta H(\sigma)}$, let $\langle\cdot\rangle_H$ be the Gibbs expectation, and let $D_\beta:=F_\Pe-F_\AP$ and $g^H_e:=\sgn(J^H_e)\langle\sigma_e\rangle_H$ for $H\in\{\Pe,\AP\}$, where $J^\Pe=J$.

\begin{theorem}[Positive temperature]\label{thm:D}
For every $\beta>0$ and $L\ge3$,
\begin{equation}\label{eq:D}
\Var D_\beta\ \le\ \Cmu\sum_{e\in S_a}\E\big(g^\Pe_e-g^\AP_e\big)^2\ =\ \Cmu\,L^{d-1}\,V_L,\qquad V_L:=\E\big(\langle\sigma_{e_0}\rangle_\Pe-\langle\sigma_{e_0}\rangle_\AP\big)^2,
\end{equation}
for any direction-$1$ edge $e_0\notin S_a$; the field $g^\AP$ does not depend on $a$.
The constant in \eqref{eq:D} does not depend on $\beta$, and for fixed $L$, $V_L\to4\rho_L$ as $\beta\to\infty$.
If $\limsup_LV_L>0$, then along a subsequence $L_k$ with $V_{L_k}\to\limsup_LV_L$, some subsequential weak limit of the laws of the periodic lifts of $(J,g^\Pe,g^\AP)$, with coordinates $(J,g,g')$, is not supported on the diagonal $\{g=g'\}$.
\end{theorem}

Reading the limiting fields in Theorem~\ref{thm:D} as (signed) bond expectations of infinite-volume Gibbs states uses a standard closure property of joint limits of finite-volume Gibbs states \cite{AW90}, \cite[Thm.~4.8, p.~57]{New97}, which we cite and do not re-prove (Remark~\ref{rem:gibbs}).

\subsection{Part II: the wall in the half-plane}\label{sec:intro-hp}

Let $\Hh=\Z\times\Z_+=\{(x,y):y\ge0\}$ with nearest-neighbour edge set $E(\Hh)$.
The couplings are i.i.d.\ with law $\mu$ satisfying the following hypothesis, which we call (L):
\begin{center}
(L)\quad $\mu$ is symmetric, has no atoms, and has support $\R$.
\end{center}
Write $\nu:=\mu^{\otimes E(\Hh)}$. The earlier version of this paper used the unbounded-support hypothesis of \cite[p.~2]{ADNS10}. Here we require full support in Part~II so that every open interval used for a change of coupling has positive probability (Remark~\ref{rem:inherited}).

For $V\subset\Hh$ let $\tS_V=\{\pm1\}^V/\{\pm1\}$ be the set of spin configurations modulo a global flip; for $\alpha\in\tS_V$, $U\subset V$ and $e=\langle x,y\rangle$ with $x,y\in V$, the restriction $\alpha|_U\in\tS_U$ and $\alpha_e=\alpha_x\alpha_y$ are well defined.
A \emph{ground-state pair} (GSP) on $\Hh$ for $J$ is an $\alpha\in\tS_\Hh$ with $\sum_{e\in\partial S}J_e\alpha_e>0$ for every finite nonempty $S\subset\Hh$ \cite[eq.~(4), p.~3]{ADNS10}.

The ADNS boxes are $\Lambda_n=[-n,n]\times[0,2n]$ on the cylinder: the sides are identified, so that the $2n+1$ \emph{wrap edges} $w_y=\langle(n,y),(n+1,y)\rangle$, $0\le y\le 2n$, join $(n,y)$ to $(-n,y)$ and carry the couplings $J_{w_y}$; we call the column of wrap edges the \emph{seam}.
The periodic and antiperiodic energies are
\[
H^{\Pe}_n(\sigma)=-\sum_{e\in E(\Lambda_n)}J_e\sigma_e-\sum_{y=0}^{2n}J_{w_y}\sigma_{(n,y)}\sigma_{(-n,y)},\qquad
H^{\AP}_n(\sigma)=-\sum_{e\in E(\Lambda_n)}J_e\sigma_e+\sum_{y=0}^{2n}J_{w_y}\sigma_{(n,y)}\sigma_{(-n,y)},
\]
where $E(\Lambda)$ is the set of edges of $\Hh$ with both endpoints in $\Lambda$; top and bottom are free.
Let $\alpha^\Pe_n,\alpha^\AP_n\in\tS_{\Lambda_n}$ be their almost surely unique GSPs.
ADNS proved \cite[Thms.~1.1--1.2, p.~4, and Thm.~2.2, p.~5]{ADNS10} that the joint law of $(J,\alpha^\Pe_n)$ converges, in the sense of finite-dimensional distributions and without passing to subsequences, to $\nu(dJ)\,\delta_{\alpha(J)}(d\alpha)$ for a measurable map $J\mapsto\alpha(J)\in\tS_\Hh$ whose value is a GSP for $\nu$-almost every $J$.
With $\theta$ the horizontal unit shift, $\alpha(\theta J)=\theta\alpha(J)$ almost surely (Lemma~\ref{lem:covariance}).

We consider other conditions on the sides and the top, always with a free bottom.
A system of class $\cG$ (Definition~\ref{def:G}) is a box $\Lambda=[a,b]\times[0,\ell]$ with energy $-\sum_{e\in E(\Lambda)}J_e\sigma_e+\Phi(\sigma|_{\partial\Lambda},J_{E_\Phi},\omega)$, where $\partial\Lambda$ is the union of the left, right and top layers of $\Lambda$, $E_\Phi\subset E(\Hh)\setminus E(\Lambda)$ is a finite set of edges, $\omega$ is auxiliary randomness independent of $J$, and constrained minimisers are almost surely unique.
It contains periodic, antiperiodic and free sides, fixed top configurations, and their combinations.
For a system in $\cG$ we write $\alpha_\Lambda\in\tS_\Lambda$ for its GSP and $\fD$ for its \emph{excitation data}: the minimisers under the constraint that the spins on a finite set equal a prescribed configuration, and the corresponding energy differences (Definition~\ref{def:excitation}, following \cite[pp.~6--7]{ADNS10}).

\begin{theorem}[Antiperiodic sides; cf.\ {\cite[\S IV]{NS98}}]\label{thm:hpA}
The joint law of $(J,\alpha^\AP_n)$ converges along the full sequence to $\nu(dJ)\,\delta_{\alpha(J)}(d\alpha)$: the antiperiodic ground metastate exists and equals $\delta_{\alpha(J)}$.
More precisely, for every $n$ the joint law of the couplings off the wrap edges and the antiperiodic excitation data equals the periodic one, so the two sequences of excitation measures have the same subsequential limits.
\end{theorem}

\begin{theorem}[Prescribed top]\label{thm:hpB}
For each $n$, fix signs $\xi_x\in\{\pm1\}$, $-n\le x\le n$, independently of the couplings.
Consider the boxes $\Lambda_n$ with periodic sides, free bottom, and top condition $\xi$, either hard-fixed ($\sigma_{(x,2n)}=\xi_x$ for all $x$) or coupled to an outside configuration $\xi$ (adding $-\sum_{x=-n}^{n}J_{\langle(x,2n),(x,2n+1)\rangle}\sigma_{(x,2n)}\xi_x$ to the energy).
Then the joint law of $(J,\alpha_n)$ converges along the full sequence to $\nu(dJ)\,\delta_{\alpha(J)}(d\alpha)$.
The same holds with antiperiodic sides.
\end{theorem}

\begin{theorem}[Free sides and arbitrary tops, averaged over translates]\label{thm:hpC}
Let $(\Lambda_n,\Phi_n)\in\cG$ with $\Lambda_n=[a_n,b_n]\times[0,\ell_n]$, $a_n\le0\le b_n$, $r_n:=\min(-a_n,b_n)\to\infty$ and $\ell_n\to\infty$, and let $\alpha_n$ be its GSP.
Let $M_n\to\infty$ with $r_n-M_n\to\infty$.
Then for every finite $U\subset\Hh$:
\begin{enumerate}[label=(\roman*),nosep]
\item $\displaystyle\frac{1}{2M_n+1}\sum_{|t|\le M_n}\Pp\big(\alpha_n|_{U+t}\neq\alpha(J)|_{U+t}\big)\to0$;
\item there are deterministic $t_n\in[-M_n,M_n]$, not depending on $U$, with $\Pp(\alpha_n|_{U+t_n}\neq\alpha(J)|_{U+t_n})\to0$ for every finite $U$;
\item if $\Lambda_n=[-n,n]\times[0,2n]$ with free sides and free top, $K^F$ is any subsequential limit of the joint laws of $(J,\alpha_n)$, and $\gamma$ denotes the GSP under $K^F$, then
\[
\E_{K^F}\Big[\frac{1}{2M+1}\#\{t\in[-M,M]:\ \gamma|_{U+t}\neq\alpha(J)|_{U+t}\}\Big]\ \xrightarrow[M\to\infty]{}\ 0 .
\]
\end{enumerate}
\end{theorem}

Here $U+t$ is the horizontal translate of $U$ by $t$.
Item (iii) says that every subsequential limit of the centred free boxes agrees with $\alpha(J)$ on a set of translates of density one in mean; it does not identify the free limit at a fixed position.

\begin{corollary}[Windows in finite boxes]\label{cor:hpD}
Let $\alpha_n$ be the GSP of $\Lambda_n$ with periodic or antiperiodic sides, or with the prescribed tops of Theorem~\ref{thm:hpB}, and let $U\subset\Hh$ be finite.
\begin{enumerate}[label=(\roman*),nosep]
\item $\Pp(\alpha_n|_U\neq\alpha(J)|_U)\to0$ along the full sequence.
\item For every $\varepsilon>0$ there are $C$ and $N$ such that $\Pp(\alpha_n|_{U+t}\neq\alpha(J)|_{U+t})\le\varepsilon$ for all $n\ge N$ and all $t$ with $U+t\subset[-n+C,n-C]\times[0,2n]$, that is, uniformly over translates at distance at least $C$ from the seam.
\item $\E\,\#\{t:\ U+t\subset\Lambda_n,\ \alpha_n|_{U+t}\neq\alpha(J)|_{U+t}\}=o(n)$.
\end{enumerate}
For free sides and free top, the count in (iii) is also $o(n)$, by Theorem~\ref{thm:hpC}.
\end{corollary}

For the next statement, the \emph{cylinder edges} of $\Lambda_n$ are the edges of $E(\Lambda_n)$ together with the wrap edges $w_y$.
Let
\[
\cW_n:=\{e\ \text{a cylinder edge}:\ e\ \text{is satisfied in exactly one of}\ \alpha^\Pe_n,\alpha^\AP_n\},
\]
where $e$ is satisfied in $\alpha^\Pe_n$ if $J_e(\alpha^\Pe_n)_e>0$, and in $\alpha^\AP_n$ if $J^\AP_e(\alpha^\AP_n)_e>0$ with $J^\AP_{w_y}=-J_{w_y}$ and $J^\AP_e=J_e$ otherwise.
For $0\le k\le2n$ let $R_k$ be the set of the $2n+1$ horizontal cylinder edges in row $k$, the wrap edge $w_k$ included, and for $0\le k<2n$ let $R'_k$ be the set of the $2n+1$ vertical edges between rows $k$ and $k+1$.

\begin{corollary}[The periodic--antiperiodic wall]\label{cor:hpE}
\leavevmode
\begin{enumerate}[label=(\arabic*),nosep]
\item For every finite $F\subset E(\Hh)$, $\Pp(\cW_n\cap F\neq\emptyset)\to0$ along the full sequence, uniformly over the horizontal translates of $F$ (on the cylinder).
\item The probability $p_n(k)$ that a given edge of $R_k$ lies in $\cW_n$ does not depend on the edge, and for each fixed $k$, $\E|\cW_n\cap R_k|=(2n+1)p_n(k)=o(n)$; the same holds for each row $R'_k$ of vertical edges.
\item For every coupling configuration without zero couplings and any minimisers of $H^\Pe_n$ and $H^\AP_n$, $|\cW_n\cap R_k|$ is odd for every $k$ (so $p_n(k)\ge1/(2n+1)$), and $\cW_n$, viewed as a set of dual edges of the cylinder embedded in the plane as an annulus, contains a dual path from the face below row $0$ to the face above row $2n$.
\item There are $k_n\to\infty$ such that $\sup\{\Pp(e\in\cW_n):\ e\in R_k\cup R'_k,\ k\le k_n\}\to0$.
\end{enumerate}
\end{corollary}

So the periodic--antiperiodic wall must cross every row, yet at every fixed height it escapes each fixed window and occupies a vanishing fraction of the row.
The statement is limited to fixed heights (and, through item~(4), to heights $k_n\to\infty$ at an unspecified rate), and it gives no rate of convergence.

\emph{Relation to the literature.}
Newman and Stein \cite[\S2.3, pp.~4--5]{NS01} remark, for the full plane, that antiperiodic boundary conditions, being flip-related to periodic ones, yield the same metastate \cite[\S IV]{NS98}, and that free or plus boundary conditions can be handled by averaging over translates.
Theorems~\ref{thm:hpA} and~\ref{thm:hpC} are the half-plane versions of these remarks for the ADNS pair, and Theorem~\ref{thm:hpB} is a variant for prescribed tops.
For the full plane, Newman and Stein \cite[p.~34]{NS26} state, as a consequence of their Theorem~6.3, that periodic, antiperiodic, free and fixed metastates in $d=2$ share one ground-state pair; Part~II proves half-plane analogues from \cite{ADNS10} without using \cite{NS26}.
ADNS use periodic sides throughout.
They remark that rectangular boxes work equally well \cite[p.~3]{ADNS10} and that their metastate definitions cover other boundary conditions \cite[p.~4]{ADNS10}, but they treat no other side or top condition.
For coupling laws that are continuous with support $\R$, Arguin and Damron \cite[Thm.~1.1]{AD14} show that the number of ground-state pairs on $\Hh$ is almost surely $1$ or almost surely infinite.
In the first case Theorems~\ref{thm:hpA}--\ref{thm:hpC} are immediate, but \cite{AD14} neither decides between the cases nor identifies the pair that other boundary conditions select.
The main new point of Part~II is Corollary~\ref{cor:hpE}; we are not aware of it in the literature.
We spell out how the excitation argument handles disconnected constraint sets and why the vertical average in the transfer proof has the independence needed for finite coupling changes.

\subsection{Ideas of the proofs}\label{sec:ideas}

\emph{Part I.}
Three facts drive Theorem~\ref{thm:A}.
First, the gradient of $D$ is carried by the wall: $\partial D/\partial J_e=-2\sigma^\Pe_e\1\{e\in W\}$ for every edge, on the seam or off it (Lemma~\ref{lem:derivative}).
Second, writing $J=(\omega,y)$ with $y$ the seam couplings, $D(\omega,-y)=-D(\omega,y)$, so $\E[D\mid\omega]=0$ and $\Var D=\E\Var(D\mid\omega)$, as in \cite{WZC26,Ste14}.
Third, a Poincar\'e inequality in each seam coupling, combined with the Efron--Stein inequality, bounds $\Var(D\mid\omega)$ by $\Cmu\,\E[|\nabla_yD|^2\mid\omega]=4\Cmu\,\E[|W\cap S_a|\mid\omega]$.
A gauge transformation moves the seam without changing $W$, and translation invariance turns $\E|W\cap S_a|$ into $\rho_L L^{d-1}$; a parity count along winding cycles gives $\rho_L\ge1/L$.
Theorem~\ref{thm:B} reads \eqref{eq:main} as the lower bound $\rho_L\ge\Var D_L/(4\Cmu L^{d-1})$ and passes to a translation-invariant limit, in which the ground-state property and the consistency of the satisfaction patterns around plaquettes survive.
Theorem~\ref{thm:C} expands $D$ in Hermite polynomials, and Theorem~\ref{thm:D} repeats the argument of Theorem~\ref{thm:A} with Gibbs bond expectations.

\emph{Part II.}
As we check step by step in Appendix~\ref{app:adns}, in the proof of ADNS the periodic side condition enters only through the horizontal translation invariance of the joint law of two limits of excitation measures (excitation metastates in ADNS's terminology) \cite[p.~15]{ADNS10}; every other step uses only four structural properties of excitation metastates, which hold for every system of class $\cG$ (Lemma~\ref{lem:four}).
A transfer lemma (Lemma~\ref{lem:transfer}) pairs any horizontally invariant limit of excitation measures of $\cG$-systems with an ADNS periodic excitation metastate and concludes that its GSP is $\alpha(J)$.
Theorems~\ref{thm:hpA}--\ref{thm:hpC} follow by producing invariant limits: by a symmetry of the coupling law (antiperiodic sides), by rotation invariance for a constant top and a sign change for prescribed tops, or by averaging over translates.
An elementary lemma (Lemma~\ref{lem:setwise}) upgrades convergence of joint laws to convergence in probability of the GSP in a window, which gives Corollary~\ref{cor:hpD}.
For Corollary~\ref{cor:hpE}, an edge off the seam lies on the wall only if the two GSPs differ near it, which has small probability by Corollary~\ref{cor:hpD}; the parity statement holds because each row cycle contains exactly one wrap edge, while each plaquette contains zero or two.

\emph{Organisation.}
Section~\ref{sec:prelim} collects the deterministic facts about ground states on the torus and the variance inequalities used in Part~I, and Sections~\ref{sec:proofA}--\ref{sec:proofD} prove Theorems~\ref{thm:A}--\ref{thm:D}.
Section~\ref{sec:hp-setting} sets up excitation data for the class $\cG$, Section~\ref{sec:transfer} proves the transfer lemma, Section~\ref{sec:hp-proofs} proves Theorems~\ref{thm:hpA}--\ref{thm:hpC}, and Section~\ref{sec:windows} proves Corollaries~\ref{cor:hpD} and~\ref{cor:hpE}.
Section~\ref{sec:open} lists what the results do not give.
Appendix~\ref{app:adns} records, step by step, where the proof of ADNS uses the boundary condition.

\part*{Part I: the wall on the torus}
\addcontentsline{toc}{part}{Part I: the wall on the torus}

\section{Ground states, the wall, and variance inequalities}\label{sec:prelim}

We keep the notation of Section~\ref{sec:intro-torus}.
Throughout this section the seam position $a$ is fixed unless stated otherwise.

\subsection{\texorpdfstring{Ground states and the derivative of $D$}{Ground states and the derivative of D}}

\begin{lemma}[Uniqueness]\label{lem:unique}
Let $G=(V,E)$ be a finite graph and let $K=(K_e)_{e\in E}$ have independent coordinates whose laws have no atoms.
Almost surely, all minimisers $\sigma$ of $H_K(\sigma)=-\sum_eK_e\sigma_e$ have the same bond configuration $(\sigma_e)_{e\in E}$; if $G$ is connected, the minimiser is unique up to a global flip.
\end{lemma}

\begin{proof}
Let $\sigma,\sigma'$ have different bond configurations, so that $\sigma_f\neq\sigma'_f$ for some edge $f$.
Then $H_K(\sigma)-H_K(\sigma')=-\sum_eK_e(\sigma_e-\sigma'_e)$ has coefficient $\mp2$ on $K_f$, so, conditionally on $(K_e)_{e\neq f}$, it vanishes for a single value of $K_f$, which has probability zero.
There are finitely many pairs.
On a connected graph the bond configuration determines $\sigma$ up to a global flip.
\end{proof}

We apply Lemma~\ref{lem:unique} to $K=J$ and to $K=J^{\AP}$ for each seam position (the coordinates of $J^\AP$ are independent and atomless).
Let $\mathcal N\subset\R^{E_L}$ be the null set of couplings for which uniqueness fails for $H_\Pe$ or for some $H_{\AP}$, or some coupling vanishes.
Off $\mathcal N$, the objects $\sigma^\Pe_e$, $\sigma^\AP_e$, $s^\Pe$, $s^\AP$ and $W$ are well defined.

\begin{lemma}[Dependence on one coupling]\label{lem:derivative}
Fix an edge $e$ and all couplings $J_f$, $f\neq e$, and write $E_\Pe(t)$, $E_\AP(t)$, $D(t)$ for the values at $J_e=t$.
\begin{enumerate}[label=(\alph*),nosep]
\item There are constants $c_1,\dots,c_4$, depending on the fixed couplings, with $E_\Pe(t)=c_1-|t-c_2|$ and $E_\AP(t)=c_3-|t-c_4|$. In particular $t\mapsto D(t)$ is $2$-Lipschitz and affine off at most two points.
\item If $J\notin\mathcal N$, then $E_\Pe$, $E_\AP$ and $D$ are differentiable in $J_e$ at $J$, with $\partial_eE_\Pe=-\sigma^\Pe_e$, with $\partial_eE_\AP=-\sigma^\AP_e$ for $e\notin S_a$ and $\partial_eE_\AP=+\sigma^\AP_e$ for $e\in S_a$, and
\begin{equation}\label{eq:derivative}
\partial_eD=-2\sigma^\Pe_e\,\1\{e\in W\},\qquad |\partial_eD|=2\cdot\1\{e\in W\}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $A_\pm=\min\{-\sum_{f\neq e}J_f\sigma_f:\sigma_e=\pm1\}$.
Then $E_\Pe(t)=\min(A_+-t,A_-+t)=\tfrac12(A_++A_-)-|t-\tfrac12(A_+-A_-)|$.
For $e\notin S_a$ the same computation applies to $E_\AP$.
For $e\in S_a$ the coupling of $e$ in $H_\AP$ is $-t$, so $E_\AP(t)=\min(A'_++t,A'_--t)=\tfrac12(A'_++A'_-)-|t+\tfrac12(A'_+-A'_-)|$ with the analogous $A'_\pm$.
Each of $E_\Pe,E_\AP$ is $1$-Lipschitz in $t$, so $D$ is $2$-Lipschitz.

(b) If $J\notin\mathcal N$, then $A_+-J_e\neq A_-+J_e$, since otherwise there would be minimisers with $\sigma_e=+1$ and with $\sigma_e=-1$, which have different bond configurations.
Hence $E_\Pe$ is differentiable at $J_e$, with derivative $-1$ if the minimum is attained with $\sigma_e=+1$ and $+1$ otherwise, i.e.\ $\partial_eE_\Pe=-\sigma^\Pe_e$; the antiperiodic case is identical, with the sign reversed on the seam.
If $e\notin S_a$, then $\partial_eD=-\sigma^\Pe_e+\sigma^\AP_e$, and $e\in W$ if and only if $\sgn(J_e\sigma^\Pe_e)\neq\sgn(J_e\sigma^\AP_e)$, i.e.\ $\sigma^\AP_e=-\sigma^\Pe_e$; so $\partial_eD=-2\sigma^\Pe_e$ on $W$ and $0$ off $W$.
If $e\in S_a$, then $\partial_eD=-\sigma^\Pe_e-\sigma^\AP_e$, and $e\in W$ if and only if $\sgn(J_e\sigma^\Pe_e)\neq\sgn(-J_e\sigma^\AP_e)$, i.e.\ $\sigma^\AP_e=\sigma^\Pe_e$; again $\partial_eD=-2\sigma^\Pe_e\1\{e\in W\}$.
\end{proof}

\begin{lemma}[Seam independence and translation covariance]\label{lem:gauge}
Let $J\notin\mathcal N$.
\begin{enumerate}[label=(\alph*),nosep]
\item For $a\neq b$ let $G\in\{\pm1\}^{T_L}$ equal $-1$ on the slab $\{x:x_1\in\{a+1,a+2,\dots,b\}\}$ (indices modulo $L$) and $+1$ elsewhere, and write $G_e=G_xG_y$. Then $J^{\AP,b}_eG_e=J^{\AP,a}_e$ for every $e\in E_L$, where $J^{\AP,c}$ denotes the antiperiodic couplings with seam $S_c$. Consequently $H_{\AP,b}(G\sigma)=H_{\AP,a}(\sigma)$, the two antiperiodic ground-state energies coincide, $\sigma^{\AP,b}=\pm G\sigma^{\AP,a}$, and $s^{\AP,b}=s^{\AP,a}$. In particular $D$ and $W$ do not depend on the seam position.
\item For $z\in\Z^d$ let $\theta_z$ act on couplings by $(\theta_zJ)_e=J_{e-z}$ and on edge configurations likewise. Then $s^\Pe(\theta_zJ)=\theta_zs^\Pe(J)$, $s^\AP(\theta_zJ)=\theta_zs^\AP(J)$ and $W(\theta_zJ)=\theta_zW(J)$.
\end{enumerate}
Hence $\Pp(e\in W)=\rho_L$ for every direction-$1$ edge $e$, $\E|W\cap S_a|=\rho_LL^{d-1}$ and $\E|W^{(1)}|=\rho_LL^d$.
\end{lemma}

\begin{proof}
(a) An edge has $G_e=-1$ exactly when one endpoint lies in the slab and the other does not.
Edges of direction $i\neq1$ have both endpoints at the same first coordinate, so $G_e=1$; an edge $\langle x,x+e_1\rangle$ has $G_e=-1$ exactly when $x_1\in\{a,b\}$.
Thus $G_e=-1$ exactly on $S_a\cup S_b$.
On $S_a$ we get $J^{\AP,b}_eG_e=-J_e=J^{\AP,a}_e$, on $S_b$ we get $(-J_e)(-1)=J_e=J^{\AP,a}_e$, and elsewhere both sides equal $J_e$.
Hence $H_{\AP,b}(G\sigma)=-\sum_eJ^{\AP,b}_eG_e\sigma_e=H_{\AP,a}(\sigma)$, so $G$ maps minimisers of $H_{\AP,a}$ to minimisers of $H_{\AP,b}$, and $\sgn(J^{\AP,b}_e(G\sigma)_e)=\sgn(J^{\AP,a}_e\sigma_e)$ for every $e$.

(b) The periodic system is translation covariant: $H_{\Pe,\theta_zJ}(\theta_z\sigma)=H_{\Pe,J}(\sigma)$ with $(\theta_z\sigma)_x=\sigma_{x-z}$.
For the antiperiodic system, $(\theta_zJ)^{\AP,a}=\theta_z(J^{\AP,a-z_1})$, so $\sigma^{\AP,a}(\theta_zJ)=\pm\theta_z\sigma^{\AP,a-z_1}(J)$ and $s^{\AP,a}(\theta_zJ)=\theta_zs^{\AP,a-z_1}(J)=\theta_zs^{\AP,a}(J)$ by (a).
Since $\theta_zJ\overset{d}{=}J$ and translations act transitively on direction-$1$ edges, $\Pp(e\in W)$ is the same for all such edges; summing over $S_a$ and over all direction-$1$ edges gives the last two identities.
\end{proof}

\begin{lemma}[Parity]\label{lem:parity}
Let $J$ have no zero coupling and let $\sigma^\Pe,\sigma^\AP$ be any minimisers of $H_\Pe$, $H_{\AP}$.
Every direction-$1$ winding cycle $\gamma=(\langle x+je_1,x+(j+1)e_1\rangle)_{j=0}^{L-1}$ contains an odd number of edges $e$ with $s^\Pe_e\neq s^\AP_e$.
Consequently, almost surely $W\neq\emptyset$ and $|W^{(1)}|\ge L^{d-1}$, and $\rho_L\ge1/L$ and $\E|W\cap S_a|\ge L^{d-2}$.
\end{lemma}

\begin{proof}
The cycle $\gamma$ contains exactly one edge of $S_a$, and $\prod_{e\in\gamma}\sigma_e=1$ for every $\sigma$ since each vertex of $\gamma$ is visited twice.
Hence
\[
\prod_{e\in\gamma}s^\Pe_es^\AP_e=\prod_{e\in\gamma}\sgn(J_e)\sgn(J^\AP_e)\cdot\prod_{e\in\gamma}\sigma^\Pe_e\cdot\prod_{e\in\gamma}\sigma^\AP_e=(-1)^{|\gamma\cap S_a|}=-1,
\]
and $s^\Pe_es^\AP_e=-1$ exactly for the edges counted.
The $L^{d-1}$ direction-$1$ winding cycles partition the direction-$1$ edges, so $|W^{(1)}|\ge L^{d-1}$; with Lemma~\ref{lem:gauge}, $L^d\rho_L=\E|W^{(1)}|\ge L^{d-1}$ and $\E|W\cap S_a|=\E|W^{(1)}|/L\ge L^{d-2}$.
\end{proof}

\subsection{Variance inequalities}

\begin{lemma}[Efron--Stein inequality {\cite{ES81}}, {\cite[\S3.1]{BLM13}}]\label{lem:ES}
Let $Y_1,\dots,Y_m$ be independent and $f(Y_1,\dots,Y_m)\in L^2$. Then $\Var f\le\sum_{i=1}^m\E\big[\Var_i f\big]$, where $\Var_i$ is the variance in $Y_i$ with the other variables fixed.
\end{lemma}

\begin{proof}
Let $\mathcal F_i=\sigma(Y_1,\dots,Y_i)$ and let $\E_i$ integrate out $Y_i$.
By independence, $\E[\E_if\mid\mathcal F_i]=\E[f\mid\mathcal F_{i-1}]$, so the martingale differences are $\Delta_i=\E[f-\E_if\mid\mathcal F_i]$, and by Jensen's inequality $\E\Delta_i^2\le\E(f-\E_if)^2=\E\Var_if$. Orthogonality gives $\Var f=\sum_i\E\Delta_i^2$.
\end{proof}

Let $\gamma_1=N(0,1)$ with density $\varphi$, let $\mathrm{He}_k$ be the monic Hermite polynomials ($\mathrm{He}_0=1$, $\mathrm{He}_{k+1}(u)=u\mathrm{He}_k(u)-\mathrm{He}_k'(u)$, $\mathrm{He}_k'=k\mathrm{He}_{k-1}$), and $h_k=\mathrm{He}_k/\sqrt{k!}$.
For a finite set $E$ and a multi-index $\alpha\in\Z_+^E$ let $h_\alpha(x)=\prod_eh_{\alpha_e}(x_e)$ and $|\alpha|=\sum_e\alpha_e$.
It is classical that $(h_\alpha)$ is an orthonormal basis of $L^2(\gamma_1^{\otimes E})$; for $f$ in this space write $\hat f_\alpha=\E[fh_\alpha]$, and let $1_e$ be the multi-index with a single $1$ at $e$.

\begin{lemma}[Hermite expansions]\label{lem:hermite}
Let $X\sim\gamma_1^{\otimes E}$, let $X'$ be an independent copy, and let $X_T=e^{-T}X+\sqrt{1-e^{-2T}}X'$.
\begin{enumerate}[label=(\alph*),nosep]
\item If $f:\R^E\to\R$ is Lipschitz, then $\widehat{(\partial_ef)}_\beta=\sqrt{\beta_e+1}\,\hat f_{\beta+1_e}$ for all $e$ and $\beta$. Hence $\E|\nabla f|^2=\sum_\alpha|\alpha|\hat f_\alpha^2$ and $\Var f=\sum_{\alpha\neq0}\hat f_\alpha^2\le\E|\nabla f|^2$.
\item (Mehler) For $f,g\in L^2(\gamma_1^{\otimes E})$ and $T\ge0$, $\E[f(X)g(X_T)]=\sum_\alpha\hat f_\alpha\hat g_\alpha e^{-|\alpha|T}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $(\mathrm{He}_k\varphi)'=(\mathrm{He}_k'-u\mathrm{He}_k)\varphi=-\mathrm{He}_{k+1}\varphi$, integration by parts gives, for an absolutely continuous $g$ of linear growth with bounded derivative, $\int g'\mathrm{He}_k\varphi\,du=\int g\mathrm{He}_{k+1}\varphi\,du$, the boundary terms vanishing; dividing by $\sqrt{k!}$ gives $\int g'h_k\varphi=\sqrt{k+1}\int gh_{k+1}\varphi$.
Apply this to the sections $x_e\mapsto f(x)$, which are Lipschitz for every value of the other coordinates, multiply by $\prod_{e'\neq e}h_{\beta_{e'}}(x_{e'})$ and integrate (Fubini).
Parseval's identity for $\partial_ef\in L^2$ then gives $\E(\partial_ef)^2=\sum_\beta(\beta_e+1)\hat f_{\beta+1_e}^2=\sum_{\alpha:\alpha_e\ge1}\alpha_e\hat f_\alpha^2$, and summing over $e$ gives the claim.

(b) Let $P_Tg(x)=\E g(e^{-T}x+\sqrt{1-e^{-2T}}X')$, so that $\E[g(X_T)\mid X]=P_Tg(X)$.
From the generating function $\sum_k\mathrm{He}_k(u)s^k/k!=e^{su-s^2/2}$ we get $\E\exp\big(s(e^{-T}u+\sqrt{1-e^{-2T}}Z)-s^2/2\big)=\exp(se^{-T}u-s^2e^{-2T}/2)$ for $Z\sim\gamma_1$, and comparing coefficients gives $P_T\mathrm{He}_k=e^{-kT}\mathrm{He}_k$; by independence $P_Th_\alpha=e^{-|\alpha|T}h_\alpha$.
Since $X_T\sim\gamma_1^{\otimes E}$, Jensen's inequality shows that $P_T$ is a contraction of $L^2(\gamma_1^{\otimes E})$, so $P_Tg=\sum_\alpha\hat g_\alpha e^{-|\alpha|T}h_\alpha$, and $\E[f(X)g(X_T)]=\E[fP_Tg]=\sum_\alpha\hat f_\alpha\hat g_\alpha e^{-|\alpha|T}$.
\end{proof}

Let $\cA$ be the class of functions in the definition of $\Cmu$: Lipschitz functions $g:\R\to\R$ that are affine on each component of $\R\setminus B_g$ for a locally finite set $B_g$.

\begin{lemma}[The Poincar\'e constant]\label{lem:poincare}
\leavevmode
\begin{enumerate}[label=(\alph*),nosep]
\item $\Var(\mu)\le\Cmu$. In particular, if $\Cmu<\infty$ then $\int t^2\,\mu(dt)<\infty$.
\item If $\Cmu<\infty$, then \eqref{eq:poincare} holds for every $g\in C^1(\R)$ with bounded derivative.
\item For $\mu=N(0,\lambda)$, $\Cmu=\lambda$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Take $g(t)=t$.
(b) Let $g_n$ be the piecewise-affine interpolation of $g$ at the nodes $\frac1n\Z$.
Then $g_n\in\cA$, its break points form a countable and hence $\mu$-null set, and off the nodes $g_n'(t)=g'(\xi)$ for some $\xi$ within $1/n$ of $t$, so $g_n'\to g'$ pointwise and boundedly.
Moreover $|g_n-g|\le2\sup|g'|/n$, and $g_n,g\in L^2(\mu)$ by (a) since they have linear growth.
Passing to the limit in \eqref{eq:poincare} for $g_n$ gives it for $g$.
(c) For $g\in\cA$ the function $u\mapsto g(\sqrt\lambda\,u)$ is Lipschitz, so Lemma~\ref{lem:hermite}(a) in one dimension gives $\Var_{N(0,\lambda)}(g)\le\int\lambda g'(\sqrt\lambda\,u)^2\gamma_1(du)=\lambda\int g'^2\,dN(0,\lambda)$; equality holds for $g(t)=t$.
\end{proof}

\section{Proof of Theorem~\ref*{thm:A}}\label{sec:proofA}

Write $J=(\omega,y)$, where $y=(J_e)_{e\in S_a}$ are the seam couplings and $\omega$ the others.
Since $H_\AP$ is $H_\Pe$ with the seam couplings negated, $E_\AP(\omega,y)=E_\Pe(\omega,-y)$ and hence
\[
D(\omega,-y)=-D(\omega,y).
\]
The two Hamiltonians differ by at most $2\sum_{e\in S_a}|y_e|$ uniformly in $\sigma$, so $|D|\le2\sum_{e\in S_a}|y_e|$, which is square-integrable by Lemma~\ref{lem:poincare}(a).
Since $\mu$ is symmetric, $y\mapsto-y$ preserves $\mu^{\otimes S_a}$; therefore $\E[D\mid\omega]=0$ and
\[
\Var D=\E\big[\Var(D\mid\omega)\big].
\]
Conditionally on $\omega$, $D$ is a square-integrable function of the independent seam couplings, and Lemma~\ref{lem:ES} gives
\[
\Var(D\mid\omega)\le\sum_{e\in S_a}\E\big[\Var_{y_e}(D)\,\big|\,\omega\big].
\]
For fixed values of all couplings but $y_e$, the map $t\mapsto D$ belongs to $\cA$ (Lemma~\ref{lem:derivative}(a)), so by \eqref{eq:poincare}
\[
\Var_{y_e}(D)\le\Cmu\int(\partial_eD)^2\,\mu(dy_e)=4\Cmu\int\1\{e\in W\}\,\mu(dy_e),
\]
where we used \eqref{eq:derivative}; it holds for $\mu$-almost every $y_e$ for almost every value of the other couplings, by Fubini's theorem applied to the null set $\mathcal N$.
Summing over $e\in S_a$ and taking expectations,
\[
\Var D\le4\Cmu\,\E|W\cap S_a|.
\]
Lemma~\ref{lem:gauge} gives $\E|W\cap S_a|=\E|W^{(1)}|/L=\rho_LL^{d-1}$ and the independence of $W$ from $a$, and Lemma~\ref{lem:parity} gives the odd crossing counts and $\rho_L\ge1/L$.
The last sentence of Theorem~\ref{thm:A} is Proposition~\ref{prop:counter} below. \qed

\begin{proposition}[$\Cmu$ cannot be replaced by $\Var\mu$]\label{prop:counter}
Let $d=1$, $L\ge3$ and let $\mu$ be uniform on $[-2,-1]\cup[1,2]$.
Then $\Var D_L\ge4$, $\E|W\cap S_a|=1/L$ and $\Var(\mu)=7/3$, so $\Var D_L>4\Var(\mu)\E|W\cap S_a|=28/(3L)$.
\end{proposition}

\begin{proof}
For $d=1$ the torus is a ring of $L$ edges and $S_a$ is a single edge.
The ring is frustrated for the couplings $K$ if and only if $\prod_e\sgn K_e=-1$; negating one coupling changes this, so exactly one of $H_\Pe,H_\AP$ is frustrated.
An unfrustrated ring has ground-state energy $-\sum_e|J_e|$ with every edge satisfied, and a frustrated one has ground-state energy $-\sum_e|J_e|+2m$, where $m=\min_e|J_e|$, with only the edge of minimal $|J_e|$ unsatisfied.
Hence $D=\pm2m$ (this ring formula is \cite[eq.~(76), p.~15]{WZC26}; see also \cite[Cor.~9.5, p.~30]{CWZ26}) and $W$ is the edge of minimal $|J_e|$, so $\E|W\cap S_a|=1/L$.
By the antisymmetry above, $\E D=0$, so $\Var D=4\E m^2\ge4$ because $m\ge1$.
Finally $\Var(\mu)=\int_1^2t^2\,dt=7/3$, and $28/(3L)\le28/9<4$ for $L\ge3$.
\end{proof}

For this law, $\Cmu=\infty$ (take $g\in\cA$ equal to $-1$ on $(-\infty,-1]$, to $1$ on $[1,\infty)$ and affine in between: then $g'=0$ $\mu$-almost everywhere while $\Var_\mu(g)=1$), so \eqref{eq:main} holds trivially; the content of Proposition~\ref{prop:counter} is that the constant of \cite[Thm.~3]{WZC26} cannot be inserted into \eqref{eq:main}.

\begin{remark}\label{rem:general-graph}
The proof of the inequality $\Var D\le4\Cmu\E|W\cap S|$ uses only Lemma~\ref{lem:unique}, Lemma~\ref{lem:derivative} and the antisymmetry, and none of these uses the torus.
It therefore holds on any finite graph, for any set $S$ of edges and the system with the couplings on $S$ negated; in this generality it covers any two boundary conditions that differ by flipping the signs of a set of couplings, the setting of Stein's remark after \cite[Thm.~1, p.~9]{Ste14}.
\end{remark}

\section{Proof of Theorem~\ref*{thm:B}}\label{sec:proofB}

Let $\Omega=\R^{E(\Z^d)}\times\{\pm1\}^{E(\Z^d)}\times\{\pm1\}^{E(\Z^d)}$ with the product topology, a Polish space; $\Qb_L$ is well defined because $s^\AP$ does not depend on the seam (Lemma~\ref{lem:gauge}(a)).

\emph{Step 1: invariance and tightness.}
Translating the lifts by $z\in\Z^d$ gives the lifts of the configurations translated by $\pi(z)$, so Lemma~\ref{lem:gauge}(b) and the translation invariance of the law of $J$ show that $\Qb_L$ is invariant under the translations of $\Z^d$.
For a finite edge set $F\subset E(\Z^d)$ and $L$ larger than the diameter of $F$ plus one, $\pi$ is injective on $F$, so the $J$-marginal of $\Qb_L$ on $F$ is $\mu^{\otimes F}$.
The other two factors are compact, so $(\Qb_L)_L$ is tight.

\emph{Step 2: the subsequence.}
Choose $L_k$ with $\Var D_{L_k}/(4\Cmu L_k^{d-1})\to c$, and pass to a further subsequence along which $\Qb_{L_k}\Rightarrow\Qb$ and $\rho_{L_k}\to\rho^*$.
By \eqref{eq:main}, $\rho_L\ge\Var D_L/(4\Cmu L^{d-1})$, so $\rho^*\ge c$.
By Step~1, $\Qb$ is translation invariant and its $J$-marginal is $\mu^{\otimes E(\Z^d)}$, which is (a).

\emph{Step 3: the ground-state inequalities.}
Fix a finite $A\subset\Z^d$.
For $L$ larger than the diameter of $A$ plus two, $\pi$ is injective on $A$ and its neighbours, and $\partial\pi(A)=\pi(\partial A)$.
Flipping the spins of $\pi(A)$ changes $H_\Pe$ by $2\sum_{e\in\partial A}J_{\pi(e)}\sigma^\Pe_{\pi(e)}$, which is nonnegative by minimality; since $J_e\sigma_e=|J_e|\,s_e$, this reads $\sum_{e\in\partial A}|J^{(L)}_e|s^{(L)}_e\ge0$ for the periodic pattern.
The same holds for $H_\AP$, because $J^\AP_e\sigma^\AP_e=|J_e|\,s^\AP_e$ on every edge, on the seam or off it.
The set $\{(J,s,s'):\sum_{e\in\partial A}|J_e|s_e\ge0,\ \sum_{e\in\partial A}|J_e|s'_e\ge0\}$ is closed and has $\Qb_L$-probability one for large $L$, so it has $\Qb$-probability one by the portmanteau theorem.

\emph{Step 4: consistency around plaquettes.}
For a plaquette $p$ (the four edges of a unit square of $\Z^d$) let $C_p$ be the event that $\prod_{e\in p}s_e=\prod_{e\in p}\sgn J_e$ and $\prod_{e\in p}s'_e=\prod_{e\in p}\sgn J_e$.
For $L\ge3$, $\pi(p)$ is a plaquette of $T_L$.
In the periodic system $\prod_{e\in p}s^\Pe_e\sgn(J_e)=\prod_{e\in p}\sigma^\Pe_e=1$.
In the antiperiodic system $\prod_{e\in p}s^\AP_e\sgn(J^\AP_e)=1$ and $\prod_{e\in p}\sgn J^\AP_e=\prod_{e\in p}\sgn J_e$, because a plaquette contains either no seam edge or two (its two direction-$1$ edges, if any, have the same first coordinate).
So $\Qb_L(C_p)=1$ for $L\ge3$.
The boundary of $C_p$ lies in $\{J_e=0\text{ for some }e\in p\}$, which is $\Qb$-null, so $C_p$ is a $\Qb$-continuity set and $\Qb(C_p)=1$.
On $\bigcap_pC_p\cap\{J_e\neq0\ \forall e\}$, the edge field $\eta_e:=s_e\sgn J_e$ has product $1$ around every plaquette.
Plaquette boundaries generate the cycle space of $\Z^d$ over $\Z/2\Z$, so $\eta$ has product $1$ around every cycle, and $\sigma_x:=\prod_{e\in\gamma_x}\eta_e$, for any path $\gamma_x$ from $0$ to $x$, defines $\sigma\in\{\pm1\}^{\Z^d}$ with $\sigma_e=\eta_e$ for every edge.
Then $J_e\sigma_e=|J_e|s_e$, so $s$ is the satisfaction pattern of $\sigma$, and by Step~3, $\sum_{e\in\partial A}J_e\sigma_e\ge0$ for every finite $A$.
The same applies to $s'$, which proves (b).

\emph{Step 5: the wall density.}
Let $e_0=\langle0,e_1\rangle$.
The event $\{s_{e_0}\neq s'_{e_0}\}$ is open and closed, so $\Qb(s_{e_0}\neq s'_{e_0})=\lim_k\Qb_{L_k}(s_{e_0}\neq s'_{e_0})=\lim_k\rho_{L_k}=\rho^*$.
The translations $\theta_{e_1},\dots,\theta_{e_d}$ are commuting measure-preserving maps of $(\Omega,\Qb)$, and by the pointwise ergodic theorem for averages over $d$-dimensional cubes \cite[Ch.~6, \S6.1]{Kre85}, applied to the bounded function $\1\{s_{e_0}\neq s'_{e_0}\}$, the limit $\delta_1$ exists $\Qb$-almost surely (the multiparameter ergodic theorem is used in the same way in \cite[proof of Prop.~1, p.~10]{NS01}).
By bounded convergence and invariance, $\E_\Qb\delta_1=\rho^*$.
Since $0\le\delta_1\le1$, $\rho^*\le\rho^*/2+\Qb(\delta_1\ge\rho^*/2)$, so $\Qb(\delta_1\ge c/2)\ge\Qb(\delta_1\ge\rho^*/2)\ge\rho^*/2\ge c/2$, which is (c).

\emph{Step 6: consequences.}
Let $\kappa_J$ be a regular conditional law of $(s,s')$ given $J$ under $\Qb$.
Its marginals are the conditional laws of $s$ and of $s'$ given $J$, that is, subsequential periodic and antiperiodic metastates (on satisfaction patterns) in the sense of \cite{AW90}.
Since $\int\kappa_J(\delta_1\ge c/2)\,\mu^{\otimes E(\Z^d)}(dJ)=\Qb(\delta_1\ge c/2)>0$, the set of $J$ with $\kappa_J(\delta_1\ge c/2)>0$ has positive probability.
For $\Qb$-almost every configuration in $\{\delta_1\ge c/2\}$, Step~4 provides ground states $\sigma,\sigma'$ whose symmetric difference, the set $\{e:s_e\neq s'_e\}$, has density $\delta_1>0$ among direction-$1$ edges; by the same ergodic theorem its densities in the other directions exist, so its density among all edges exists and is at least $\delta_1/d>0$.
This is incongruence in the sense of \cite[p.~9]{NS01}.

For the contrapositive, suppose every subsequential limit $\Qb$ satisfies $\Qb(s_{e_0}\neq s'_{e_0})=0$.
By Step~1, every subsequence of $(\Qb_L)$ has a further subsequence converging to some $\Qb$, along which $\rho_L=\Qb_L(s_{e_0}\neq s'_{e_0})\to0$ since the event is open and closed.
Hence $\rho_L\to0$, and $\Var D_L\le4\Cmu\rho_LL^{d-1}=o(L^{d-1})$ by \eqref{eq:main}. \qed

\section{Proof of Theorem~\ref*{thm:C}}\label{sec:proofC}

Let $\mu=N(0,1)$; then $\Cmu=1$ by Lemma~\ref{lem:poincare}(c).
Each of $E_\Pe,E_\AP$ is a minimum of finitely many linear functions of $J$ with coefficients in $\{\pm1\}$, so $D$ is Lipschitz, and its partial derivatives are given almost surely by \eqref{eq:derivative}.
In particular $\Delta=-\nabla D$ satisfies $\Delta_e=2\sigma^\Pe_e\1\{e\in W\}$ and $|\Delta|^2=4|W|$.
Lemma~\ref{lem:hermite}(a) gives $\Var D=\sum_{\alpha\neq0}\hat D_\alpha^2$ and $\E|\nabla D|^2=\sum_\alpha|\alpha|\hat D_\alpha^2<\infty$, and Lemma~\ref{lem:hermite}(b) applied to $f=g=\partial_eD$, together with the coefficient identity of Lemma~\ref{lem:hermite}(a), gives
\[
\E\big[\partial_eD(J)\,\partial_eD(J_T)\big]=\sum_\beta(\beta_e+1)\hat D_{\beta+1_e}^2e^{-|\beta|T}=\sum_{\alpha:\alpha_e\ge1}\alpha_e\hat D_\alpha^2e^{-(|\alpha|-1)T}.
\]
Summing over $e$,
\begin{equation}\label{eq:Hexp}
\mathcal H(T)=\sum_{\alpha\neq0}|\alpha|\hat D_\alpha^2\,e^{-(|\alpha|-1)T}.
\end{equation}
So $\mathcal H$ is a nonnegative combination of decreasing exponentials, hence completely monotone; $\mathcal H(0)=\E|\nabla D|^2=4\E|W|$; and $\int_0^\infty e^{-t}\mathcal H(t)\,dt=\sum_{\alpha\neq0}\hat D_\alpha^2=\Var D$, which is \eqref{eq:varformula}.

\emph{Upper bounds.}
For $x=e^{-T}\in(0,1)$ and $k\ge1$, $1-x^k=(1-x)\sum_{j<k}x^j\ge(1-x)kx^{k-1}$.
By \eqref{eq:Hexp},
\[
(1-e^{-T})\mathcal H(T)=\sum_{\alpha\neq0}\hat D_\alpha^2\,|\alpha|e^{-(|\alpha|-1)T}(1-e^{-T})\le\sum_{\alpha\neq0}\hat D_\alpha^2\,(1-e^{-|\alpha|T})\le\Var D .
\]
Theorem~\ref{thm:A} with $\Cmu=1$ gives $\Var D\le4\E|W^{(1)}|/L$, which proves \eqref{eq:C1}.
By Lemma~\ref{lem:parity}, $\E|\Delta(J)|^2=4\E|W|\ge4\E|W^{(1)}|>0$, and dividing \eqref{eq:C1} by it gives \eqref{eq:C2}.

\emph{Lower bound.}
If $\Var D=0$, then $\hat D_\alpha=0$ for all $\alpha\neq0$ and $\mathcal H(0)=0$, contradicting $\mathcal H(0)=4\E|W|>0$; so $\Var D>0$.
Let $Y$ be a random variable with $\Pp(Y=k-1)=\sum_{|\alpha|=k}|\alpha|\hat D_\alpha^2/\mathcal H(0)$ for $k\ge1$.
By \eqref{eq:Hexp}, $\E e^{-TY}=\mathcal H(T)/\mathcal H(0)$ and $\E(1+Y)^{-1}=\Var D/\mathcal H(0)=v$.
Chatterjee's Lemma~3.9 \cite[p.~26]{Cha09} states that for $Y\ge0$ with $v=\E(1+Y)^{-1}$, $\E e^{-tY}\ge\frac12ve^{-t(2-v)/v}$ for all $t\ge0$ (its proof uses $\E X\le\varepsilon+\Pp(X\ge\varepsilon)$ for $X\in[0,1]$, applied to $X=(1+Y)^{-1}$ and $\varepsilon=v/2$, which gives $\Pp((1+Y)^{-1}\ge v/2)\ge v/2$).
Hence $\mathcal H(T)\ge\frac12\mathcal H(0)ve^{-T(2-v)/v}=\frac12\Var D\,e^{-T(2-v)/v}$, which is \eqref{eq:C3}.
Finally $v=\Var D/(4\E|W|)\le\E|W^{(1)}|/(L\,\E|W|)\le1/L$. \qed

\section{Proof of Theorem~\ref*{thm:D}}\label{sec:proofD}

Fix $\beta>0$.
The free energies are smooth functions of $J$, with $\partial_eF_\Pe=-\langle\sigma_e\rangle_\Pe$, and $\partial_eF_\AP=-\langle\sigma_e\rangle_\AP$ for $e\notin S_a$, $\partial_eF_\AP=+\langle\sigma_e\rangle_\AP$ for $e\in S_a$.
Since $\sgn J^\Pe_e=\sgn J_e$, and $\sgn J^\AP_e$ equals $\sgn J_e$ off the seam and $-\sgn J_e$ on it,
\begin{equation}\label{eq:Dbeta-derivative}
\partial_eD_\beta=-\sgn(J_e)\big(g^\Pe_e-g^\AP_e\big)\qquad\text{for every edge }e\text{ with }J_e\neq0 .
\end{equation}
In particular $|\partial_eD_\beta|=|g^\Pe_e-g^\AP_e|\le2$.

\begin{lemma}\label{lem:g-gauge}
The field $g^\AP$ does not depend on the seam position, and $g^\Pe(\theta_zJ)=\theta_zg^\Pe(J)$, $g^\AP(\theta_zJ)=\theta_zg^\AP(J)$.
Consequently $\E(g^\Pe_e-g^\AP_e)^2=V_L$ for every direction-$1$ edge $e$, and for $e\notin S_a$, $(g^\Pe_e-g^\AP_e)^2=(\langle\sigma_e\rangle_\Pe-\langle\sigma_e\rangle_\AP)^2$.
\end{lemma}

\begin{proof}
With $G$ as in Lemma~\ref{lem:gauge}(a), $H_{\AP,b}(G\sigma)=H_{\AP,a}(\sigma)$, so the Gibbs measure with seam $S_b$ is the image under $\sigma\mapsto G\sigma$ of the one with seam $S_a$, and $\langle\sigma_e\rangle_{\AP,b}=G_e\langle\sigma_e\rangle_{\AP,a}$.
Since $J^{\AP,b}_e=G_eJ^{\AP,a}_e$, the products $\sgn(J^{\AP,c}_e)\langle\sigma_e\rangle_{\AP,c}$ agree for $c=a,b$.
Translation covariance follows as in Lemma~\ref{lem:gauge}(b).
For a direction-$1$ edge $e$ choose a seam not containing $e$; then $\sgn J^\AP_e=\sgn J^\Pe_e$ and the last identity holds, and translation invariance shows that $\E(g^\Pe_e-g^\AP_e)^2$ does not depend on $e$.
\end{proof}

\emph{The variance bound.}
As in Section~\ref{sec:proofA}, $F_\AP(\omega,y)=F_\Pe(\omega,-y)$, so $D_\beta(\omega,-y)=-D_\beta(\omega,y)$; the Hamiltonians differ by at most $2\sum_{e\in S_a}|y_e|$, so $|D_\beta|\le2\sum_{e\in S_a}|y_e|\in L^2$.
Hence $\Var D_\beta=\E\Var(D_\beta\mid\omega)\le\sum_{e\in S_a}\E\Var_{y_e}(D_\beta)$ by Lemma~\ref{lem:ES}.
With the other couplings fixed, $t\mapsto D_\beta$ is $C^1$ with derivative bounded by $2$, so Lemma~\ref{lem:poincare}(b) and \eqref{eq:Dbeta-derivative} give $\Var_{y_e}(D_\beta)\le\Cmu\int(g^\Pe_e-g^\AP_e)^2\,\mu(dy_e)$.
Summing over $e\in S_a$ and using Lemma~\ref{lem:g-gauge} gives \eqref{eq:D}; nothing in this argument depends on $\beta$.

\emph{The limit $\beta\to\infty$.}
For $J\notin\mathcal N$ the Gibbs measures of $H_\Pe$ and $H_\AP$ concentrate on $\pm\sigma^\Pe$ and $\pm\sigma^\AP$, so $\langle\sigma_e\rangle_\Pe\to\sigma^\Pe_e$ and $\langle\sigma_e\rangle_\AP\to\sigma^\AP_e$.
For a direction-$1$ edge $e_0\notin S_a$, $(\sigma^\Pe_{e_0}-\sigma^\AP_{e_0})^2=4\cdot\1\{e_0\in W\}$ (proof of Lemma~\ref{lem:derivative}(b)), and bounded convergence gives $V_L\to4\Pp(e_0\in W)=4\rho_L$.

\emph{The joint limit.}
By Lemma~\ref{lem:g-gauge} the periodic lifts of $(J,g^\Pe,g^\AP)$ are well defined; let $\Qb^\beta_L$ be their law on $\R^{E(\Z^d)}\times[-1,1]^{E(\Z^d)}\times[-1,1]^{E(\Z^d)}$.
As in Section~\ref{sec:proofB}, $\Qb^\beta_L$ is translation invariant and the family is tight.
Let $V^*=\limsup_LV_L>0$, choose $L_k$ with $V_{L_k}\to V^*$ and a further subsequence with $\Qb^\beta_{L_k}\Rightarrow\Qb^\beta$.
For a direction-$1$ edge $e_0$ of $\Z^d$, $(g,g')\mapsto(g_{e_0}-g'_{e_0})^2$ is bounded and continuous, and by Lemma~\ref{lem:g-gauge} its $\Qb^\beta_L$-expectation is $V_L$.
Hence $\E_{\Qb^\beta}(g_{e_0}-g'_{e_0})^2=V^*>0$, and $\Qb^\beta(g_{e_0}\neq g'_{e_0})>0$. \qed

\begin{remark}[Gibbs-state reading]\label{rem:gibbs}
To read the limiting fields $g,g'$ as $\sgn(J_e)$ times the bond expectations of infinite-volume Gibbs states for $J$, one carries the full finite-volume Gibbs states along and uses that subsequential limits of the joint law of the couplings and a finite-volume Gibbs state are supported on infinite-volume Gibbs states for the couplings \cite{AW90}, \cite[Thm.~4.8, p.~57, and App.~B, Lemmas~B.2--B.4]{New97}.
For the antiperiodic torus the Gibbs measure has no periodic lift; its marginal on a window is defined by moving the seam outside the window (Lemma~\ref{lem:g-gauge}), which determines it up to a global flip, and this is harmless because the torus measures are flip invariant.
We cite this closure property and do not re-prove it; Theorem~\ref{thm:D} does not use it.
\end{remark}

\part*{Part II: the wall in the half-plane}
\addcontentsline{toc}{part}{Part II: the wall in the half-plane}

\section{Excitation data for general boundary conditions}\label{sec:hp-setting}

We keep the notation of Section~\ref{sec:intro-hp}.
The shift $\theta$ acts on $\Hh$ by $(x,y)\mapsto(x+1,y)$, on couplings by $(\theta J)_e=J_{\theta^{-1}e}$, and on $\alpha\in\tS_\Hh$ by $(\theta\alpha)_z=\alpha_{\theta^{-1}z}$.

\subsection{The ADNS pair}

We use the following results of ADNS under (L).
The laws $K_n$ of $(J,\alpha^\Pe_n)$ converge in finite-dimensional distributions to a probability measure $K$, which is supported on pairs $(J,\alpha)$ with $\alpha$ a GSP for $J$ \cite[Thm.~1.1, p.~4]{ADNS10}.
For any two subsequential limits $K^\#$, $K'^\#$ of the periodic excitation measures (Definition~\ref{def:excitation} below), the GSPs sampled independently from their conditional laws given $J$ coincide almost surely; consequently there is a measurable map $J\mapsto\alpha(J)$ with $K(dJ,d\alpha)=\nu(dJ)\delta_{\alpha(J)}(d\alpha)$ \cite[Thm.~2.2, p.~5, and Thm.~1.2, p.~4]{ADNS10}.

\begin{lemma}[Covariance]\label{lem:covariance}
$\alpha(\theta J)=\theta\alpha(J)$ for $\nu$-almost every $J$.
\end{lemma}

\begin{proof}
On the cylinder, the periodic system with couplings rotated by one column is the rotated system, and the coupling law is invariant under rotation.
Hence $K_n(G)=K_n(\theta^{-1}G)$ for every event $G$ that depends on couplings and spins in a window which, together with its translate by one column, lies inside the box away from the side columns and the top; letting $n\to\infty$, $K$ is $\theta$-invariant (this is the invariance noted in \cite[p.~15]{ADNS10}).
Thus $(\theta J,\theta\alpha(J))$ has law $K$, so its conditional law of the second coordinate given the first is $\delta_{\alpha(\cdot)}$ by uniqueness of disintegration, i.e.\ $\theta\alpha(\theta^{-1}J')=\alpha(J')$ for $\nu$-almost every $J'$.
\end{proof}

\subsection{\texorpdfstring{The class $\cG$ and excitation data}{The class G and excitation data}}

\begin{definition}[Class $\cG$]\label{def:G}
A system of class $\cG$ is a box $\Lambda=[a,b]\times[0,\ell]$ ($a<b$, $\ell\ge1$) with energy
\[
H_\Lambda(\sigma)=-\sum_{e\in E(\Lambda)}J_e\sigma_e+\Phi(\sigma|_{\partial\Lambda},J_{E_\Phi},\omega),\qquad\sigma\in\{\pm1\}^\Lambda,
\]
where $\partial\Lambda=(\{a,b\}\times[0,\ell])\cup([a,b]\times\{\ell\})$ is the union of the left, right and top layers (the bottom layer is not included), $E_\Phi\subset E(\Hh)\setminus E(\Lambda)$ is a finite set of edges, $\omega$ is a random variable independent of $J$, and $\Phi$ is measurable with values in $\R\cup\{+\infty\}$ and not identically $+\infty$.
We require:
\begin{enumerate}[label=(Uniq),leftmargin=*,nosep]
\item almost surely, for every finite $A\subset\Lambda\setminus\partial\Lambda$ and $\eta_A\in\tS_A$, all minimisers of $H_\Lambda$ on $\{\sigma:\sigma|_A\in\{\eta_A,-\eta_A\}\}$ have the same class in $\tS_\Lambda$.
\end{enumerate}
The translate $(\Lambda+t,\Phi_t)$ carries the boundary condition along:
\[
\Phi_t(\sigma,J_{E_\Phi+t},\omega)=\Phi\big(\theta^{-t}\sigma,(\theta^{-t}J)_{E_\Phi},\omega\big).
\]
\end{definition}

\emph{Examples.}
Periodic sides: $\Phi=-\sum_{y=0}^{\ell}J_{\langle(b,y),(b+1,y)\rangle}\sigma_{(b,y)}\sigma_{(a,y)}$ with $E_\Phi$ the wrap edges; antiperiodic sides: the same with $+$; free sides and top: $\Phi=0$; a top configuration $\xi$ coupled from outside: $\Phi=-\sum_xJ_{\langle(x,\ell),(x,\ell+1)\rangle}\sigma_{(x,\ell)}\xi_x$; a hard-fixed top: $\Phi=0$ if $\sigma|_{[a,b]\times\{\ell\}}=\xi$ and $+\infty$ otherwise; and sums of a side term and a top term.
For all of these, (Uniq) holds: two admissible configurations of different classes in $\tS_\Lambda$ differ on some edge $f$ of the connected graph $(\Lambda,E(\Lambda))$, so their energy difference is a linear form in the couplings with coefficient $\pm2$ on $J_f$, and $J_f$ does not occur in $\Phi$; conditionally on the other couplings and on $\omega$ it vanishes for a single value of $J_f$, which has probability zero, and there are finitely many pairs.
The ADNS boxes $\Lambda_n$ with periodic or antiperiodic sides are of class $\cG$, and so are the boxes of Theorems~\ref{thm:hpB} and~\ref{thm:hpC}.

\begin{definition}[Excitation data {\cite[pp.~6--7]{ADNS10}}]\label{def:excitation}
Let $(\Lambda,\Phi)\in\cG$ and let $A\subset\Lambda\setminus\partial\Lambda$ be finite.
For $\eta_A\in\tS_A$ let $\alpha^{\eta_A}\in\tS_\Lambda$ be the class of the minimisers of $H_\Lambda$ subject to $\sigma|_A\in\{\eta_A,-\eta_A\}$, and let $H_\Lambda(\alpha^{\eta_A})$ be the minimal value (for a Hamiltonian that is not flip invariant we minimise over both representatives).
With $H_{J_A}(\eta_A)=-\sum_{e\in E(A)}J_e(\eta_A)_e$ and $\fh(\eta_A,\eta'_A,J_A)=H_{J_A}(\eta_A)-H_{J_A}(\eta'_A)$, the \emph{exterior energy difference} is
\[
\Dext(\eta_A,\eta'_A)=\big[H_\Lambda(\alpha^{\eta_A})-H_{J_A}(\eta_A)\big]-\big[H_\Lambda(\alpha^{\eta'_A})-H_{J_A}(\eta'_A)\big].
\]
The excitation data $\fD=\fD_{\Lambda,\Phi}$ is the family $(\alpha^{\eta_A},\Dext(\eta_A,\eta'_A))$ over finite $A\subset\Lambda\setminus\partial\Lambda$ and $\eta_A,\eta'_A\in\tS_A$; for the other finite $A\subset\Hh$ we set $\alpha^{\eta_A}$ to the class of the all-plus configuration and $\Dext=0$, a convention that is invariant under translations.
For extension to $\Hh$, take the representative with lower-left spin $+1$, set all exterior spins to $+1$, and pass to the pair modulo global flip.
The \emph{excitation measure} $K^\#_{\Lambda,\Phi}$ is the joint law of $(J,\fD)$, with $J\sim\nu$ on all of $E(\Hh)$.
The GSP $\alpha_\Lambda$ is $\alpha^{\eta_\emptyset}$.
\end{definition}

Excitation measures live on the Polish space $\R^{E(\Hh)}\times\prod_{A,\eta_A,\eta'_A}(\tS_\Hh\times\R)$, and convergence means convergence of finite-dimensional distributions.
Translation acts on data by $(\theta\fD)_{A+1}=\theta(\fD_A)$, and since the system $(\Lambda+1,\Phi_1)$ at couplings $\theta J$ is the translate of $(\Lambda,\Phi)$ at $J$,
\begin{equation}\label{eq:K-covariance}
K^\#_{\Lambda+t,\Phi_t}=(\theta^t)_*K^\#_{\Lambda,\Phi}\qquad(t\in\Z).
\end{equation}

\begin{lemma}[The four properties of ADNS, and tightness]\label{lem:four}
Let $(\Lambda,\Phi)\in\cG$ and let $A\subset\Lambda\setminus\partial\Lambda$ be finite. Almost surely:
\begin{enumerate}[label=(\arabic*),nosep]
\item for every $\eta_A$ and every finite nonempty $S\subset\Lambda\setminus(A\cup\partial\Lambda)$, $\sum_{e\in\partial S}J_e\alpha^{\eta_A}_e>0$;
\item $\Dext(\eta_A,\eta'_A)+\Dext(\eta'_A,\eta''_A)=\Dext(\eta_A,\eta''_A)$;
\item the data $(\alpha^{\eta_A},\Dext(\eta_A,\eta'_A))_{\eta_A,\eta'_A}$ are a measurable function of $(J_{E(\Hh)\setminus E(A)},\omega)$;
\item for $A'\subset A$ and $\eta_{A'}\in\tS_{A'}$, let $\eta^*_A$ be the element of $\tS_A$ that extends $\eta_{A'}$ and satisfies $\Dext(\eta_A,\eta^*_A)+\fh(\eta_A,\eta^*_A,J_A)\ge0$ for all $\eta_A$ extending $\eta_{A'}$; it is almost surely unique, and, with $\eta'^*_A$ defined in the same way from $\eta'_{A'}$,
\[
\alpha^{\eta_{A'}}=\alpha^{\eta^*_A},\qquad \Dext(\eta_{A'},\eta'_{A'})=\Dext(\eta^*_A,\eta'^*_A)+\fh(\eta^*_A,\eta'^*_A,J_A)-\fh(\eta_{A'},\eta'_{A'},J_{A'});
\]
\item $|\Dext(\eta_A,\eta'_A)|\le2\sum_{e\in\partial A}|J_e|$, where $\partial A$ is the set of edges of $\Hh$ with exactly one endpoint in $A$.
\end{enumerate}
\end{lemma}

Properties (1)--(4) are those listed in \cite[p.~7]{ADNS10} (relation (4) is their (7)), with $S$ restricted in (1) to sets that avoid $\partial\Lambda$; only such sets matter in the limit.

\begin{proof}
Since $A\cap\partial\Lambda=\emptyset$ and the bottom of $\Hh$ is free, every neighbour in $\Hh$ of a point of $A$ lies in $\Lambda$, so $\partial A\subset E(\Lambda)$; the same holds for $S$ in (1).

(1) Let $\sigma$ be a minimiser representing $\alpha^{\eta_A}$ and let $\sigma^S$ be $\sigma$ with the spins in $S$ flipped.
Since $S\cap A=\emptyset$, $\sigma^S$ satisfies the constraint, and since $S\cap\partial\Lambda=\emptyset$, $\Phi$ is unchanged, so $H_\Lambda(\sigma^S)-H_\Lambda(\sigma)=2\sum_{e\in\partial S}J_e\sigma_e$.
As $\emptyset\neq S\neq\Lambda$, $\sigma^S$ has a different class from $\sigma$, so by (Uniq) it is not a minimiser and the difference is positive.

(2) The three differences telescope.

(3) No coupling $J_e$ with $e\in E(A)$ occurs in $H_\Lambda-H_{J_A}$, because $E_\Phi\cap E(\Lambda)=\emptyset$.
On the constraint set $\{\sigma|_A=\pm\eta_A\}$, $H_{J_A}(\sigma|_A)=H_{J_A}(\eta_A)$ is constant, since it is flip invariant.
So $\alpha^{\eta_A}$ minimises $H_\Lambda-H_{J_A}$ on the constraint set, and $H_\Lambda(\alpha^{\eta_A})-H_{J_A}(\eta_A)$ is its minimal value; both depend only on $(J_{E(\Hh)\setminus E(A)},\omega)$.

(4) The constrained minimum over $\{\sigma|_{A'}=\pm\eta_{A'}\}$ is the minimum over the $\eta_A$ extending $\eta_{A'}$ of the minimum over $\{\sigma|_A=\pm\eta_A\}$; by (Uniq) the minimising $\eta_A$ is unique, and writing the energies as exterior plus interior parts gives the identities.

(5) Let $\sigma'$ represent $\alpha^{\eta'_A}$ and let $\tau$ be $\sigma'$ with its spins on $A$ replaced by a representative of $\eta_A$.
Then $\tau$ satisfies the constraint for $\eta_A$, $\Phi$ is unchanged, and only the edges of $E(A)$ and $\partial A$ change their terms, so
$[H_\Lambda(\tau)-H_{J_A}(\eta_A)]-[H_\Lambda(\sigma')-H_{J_A}(\eta'_A)]=-\sum_{e\in\partial A}J_e(\tau_e-\sigma'_e)\le2\sum_{e\in\partial A}|J_e|$.
Minimality of $\alpha^{\eta_A}$ gives $\Dext(\eta_A,\eta'_A)\le2\sum_{\partial A}|J_e|$, and exchanging the roles gives the lower bound.
\end{proof}

By (5), the law of each excitation energy is dominated by a law that does not depend on the box; with the compactness of $\tS_\Hh$ and the fixed law of $J$, every sequence of excitation measures of $\cG$-systems (or of their convex combinations) whose boxes eventually contain every finite set away from their sides and top is tight.
The bound in (5) allows $A$ to touch the bottom of the box, which is what the tightness of the vertically shifted measures in \cite[\S3.2, p.~17]{ADNS10} requires.

\begin{definition}\label{def:admissible}
A sequence $(\bar K_n)$ of probability measures is \emph{$\cG$-admissible} if each $\bar K_n$ is a finite convex combination of excitation measures $K^\#_{\Lambda_{n,i},\Phi_{n,i}}$ of systems in $\cG$ and, for every finite $S\subset\Hh$ and $r\ge0$, for all large $n$ every box $\Lambda_{n,i}$ with positive weight contains the $r$-neighbourhood of $S$ in $\Hh$, and this neighbourhood does not meet $\partial\Lambda_{n,i}$.
\end{definition}

\begin{lemma}[Closure]\label{lem:closure}
Let $K^\#$ be a subsequential limit of a $\cG$-admissible sequence.
Then the $J$-marginal of $K^\#$ is $\nu$, and $K^\#$-almost surely, for every finite $A\subset\Hh$:
\begin{enumerate}[label=(\arabic*),nosep]
\item $\sum_{e\in\partial S}J_e\alpha^{\eta_A}_e>0$ for every $\eta_A$ and every finite nonempty $S\subset\Hh\setminus A$;
\item property (2) of Lemma~\ref{lem:four} holds;
\item under $K^\#$, the data for $A$ together with $J_{E(\Hh)\setminus E(A)}$ are independent of $J_{E(A)}$;
\item property (4) of Lemma~\ref{lem:four} holds, including uniqueness for every finite $A$;
\item property (5) of Lemma~\ref{lem:four} holds.
\end{enumerate}
\end{lemma}

ADNS state that measures with properties (1)--(4) are closed under convex combinations and limits \cite[p.~7]{ADNS10}; we spell out the two points where a limit needs an argument, the strictness in (1) and the uniqueness in (4).

\begin{proof}
For fixed $A$ and $S$, the finite-volume statements hold for every component of $\bar K_n$ once $n$ is large, by Lemma~\ref{lem:four} and admissibility, and they are preserved by convex combinations.
The non-strict form of (1), the identities (2) and (4) in their ``some minimiser'' form, and (5) are closed conditions on finitely many coordinates, so they pass to limits by the portmanteau theorem.
For (3), in each component the data for $A$ together with $J_{E(\Hh)\setminus E(A)}$ are a function of $(J_{E(\Hh)\setminus E(A)},\omega)$, hence independent of $J_{E(A)}$, whose law $\mu^{\otimes E(A)}$ does not depend on $n$; independence with a fixed marginal is preserved under convex combinations and weak limits.

\emph{Strictness in (1).}
Fix $A$, $\eta_A$, $S$ and an edge $f\in\partial S$, and let $A^+=A\cup f$ (the endpoints of $f$ added).
By (4), $\alpha^{\eta_A}=\alpha^{\eta_{A^+}}$ for one of the finitely many $\eta_{A^+}$ extending $\eta_A$.
For each such $\eta_{A^+}$, $\sum_{e\in\partial S}J_e\alpha^{\eta_{A^+}}_e=\pm J_f+R$, where $R$ is a function of the data for $A^+$, of $J_{E(\Hh)\setminus E(A^+)}$ and of $J_{E(A^+)\setminus\{f\}}$; by (3) for $A^+$ and the independence of the coordinates of $J$, $R$ is independent of $J_f$.
Since $J_f$ has no atoms, $\pm J_f+R=0$ has probability zero, and so does the union over $\eta_{A^+}$.

\emph{Uniqueness in (4).}
Write $D_A(\eta,\xi)=\Dext(\eta,\xi)+\fh(\eta,\xi,J_A)$.
For finite connected $B$, distinct $\zeta,\zeta'\in\tS_B$ differ on some bond $f\in E(B)$.
Given the data for $B$ and the other couplings, $D_B(\zeta,\zeta')$ is affine in $J_f$ with slope $\pm2$, so by (3) and atomlessness it is almost surely nonzero.
By countability this holds simultaneously for all such $B$ and pairs.
Now enclose any finite $A$ in a finite connected $B$.
For distinct $\eta,\xi\in\tS_A$, the energy identity in (4) gives
$D_A(\eta,\xi)=D_B(\widehat\eta,\widehat\xi)$
for minimising extensions to $B$.
These extensions are distinct on restriction to $A$, so $D_A(\eta,\xi)\ne0$.
Thus no two candidates in (4) tie.

\end{proof}

\begin{remark}[Two bonds and the support hypothesis]\label{rem:inherited}
For the two-edge calculation in \cite[pp.~9--11, Prop.~2.7]{ADNS10}, let $A$ consist of the endpoints of distinct edges $b,e$.
Fix $\eta_0\in\tS_A$ and for $s,t\in\{\pm1\}$ put
\[
 W_{st}=\min_{\substack{\eta\in\tS_A\\ \eta_b=s,\ \eta_e=t}}
 \left\{\Dext(\eta,\eta_0)-
 \sum_{f\in E(A)\setminus\{b,e\}}J_f\eta_f\right\}.
\]
All four sign pairs occur since two distinct edges form a forest.
For disjoint edges the minimum includes both relative orientations of their endpoint pairs.
For fixed $s,t$ the objective differences are $D_A$, so the minimiser $\eta_{st}$ is almost surely unique.
By (3), the four values and the states $\alpha^{\eta_{st}}$ are jointly independent of $(J_b,J_e)$.
By (4), minimising $W_{st}-sJ_b-tJ_e$ with one sign fixed or both free gives the corresponding one-edge excitation or ground state.
Thus the exterior differences for the two prescribed bonds in \cite[p.~9]{ADNS10} are the differences of the $W_{st}$.

Conditionally on the two critical values for a single bond and the corresponding exterior excitation data, the chance of a disagreement is the $\mu$-mass of the interval between those values \cite[pp.~11--12]{ADNS10}.
Distinct values therefore give positive probability under (L), as needed for (12) to imply (11) there.
An unbounded law may have gaps. The same support issue arises when a rung energy must be lowered by an amount in a prescribed open interval \cite[p.~17]{NS01}.

\end{remark}

\section{The transfer lemma}\label{sec:transfer}

\begin{lemma}[Transfer]\label{lem:transfer}
Let $K^\#$ be a subsequential limit of a $\cG$-admissible sequence, and suppose that $K^\#$ is invariant under $\theta$.
Then $K^\#$-almost surely $\alpha^{\eta_\emptyset}=\alpha(J)$: the GSP of $K^\#$ is the ADNS pair.
\end{lemma}

\begin{proof}
Let $K'^\#$ be a subsequential limit of the ADNS periodic excitation measures $K^\#_{\Lambda_n}$.
Write $K^\#_J$, $K'^\#_J$ for the conditional laws of the data given $J$, and let
\[
\mu^\#:=\big(K^\#_J\times K'^\#_J\big)\,\nu(dJ),
\]
the joint law of $J$ and of two families of data, $\alpha$-data sampled from $K^\#_J$ and $\beta$-data from $K'^\#_J$, conditionally independent given $J$.
This is the measure of \cite[eq.~(18), p.~15]{ADNS10}, with the first factor replaced by $K^\#$.

\emph{Invariance.}
Since $\nu$ is $\theta$-invariant and conditional laws on Polish spaces are unique up to null sets, the $\theta$-invariance of $K^\#$ is equivalent to the covariance $K^\#_{\theta J}=\theta_*K^\#_J$ for $\nu$-almost every $J$; the same holds for $K'^\#$, which is $\theta$-invariant by the rotation invariance of the periodic cylinder (as in Lemma~\ref{lem:covariance}).
Hence the image of $\mu^\#$ under $\theta$ is $\int(K^\#_{\theta J}\times K'^\#_{\theta J})\,\nu(dJ)=\mu^\#$.
This is exactly the horizontal invariance that ADNS derive from their boundary condition \cite[p.~15]{ADNS10}.

\emph{Structural properties.}
By Lemma~\ref{lem:closure}, each of $K^\#$ and $K'^\#$ has the properties of \cite[Lemma~2.4, p.~7]{ADNS10}; for the conditional law of $\mu^\#$ given $J$, property 3 holds because each factor's data for $A$ are independent of $J_{E(A)}$ given the other couplings, and the other properties hold factor by factor.

\emph{Propagation up to the free boundary.}
Under the half-plane joint law $\mu^\#$ just defined, we give the implication of \cite[Cor.~2.9]{ADNS10} used below directly, including at the bottom.
Suppose a bond $b$ has zero probability of disagreement. For any incident plaquette take its four vertices as $A$ and condition only on the two arrays indexed by this $A$. Their joint independence from the four interior couplings is essential here. For $\gamma=\alpha,\beta$ let $M^\gamma_s$ be the minimum of the exterior offsets plus internal energy subject to product $s$ at $b$, omitting $-sJ_b$. This is a continuous piecewise affine function of the other three couplings.
For almost every choice of arrays, the thresholds $(M^\gamma_+-M^\gamma_-)/2$ of the two states agree everywhere. A strict difference anywhere would give an open set of four couplings producing disagreement, with positive probability by joint independence and (L). Hence
\[
 M^\alpha_+-M^\beta_+=M^\alpha_--M^\beta_-
\]
identically in the other couplings.

If there were disagreement on the plaquette at a sample with unique minima and common $b$-sign, exactly two edges $e,d$ would disagree by parity. Write $h$ for the common product at the fourth edge $c$.
Increase $hJ_c$ enough that for either prescribed sign at $b$ each array prefers product $h$ at $c$, also in a neighbourhood of the remaining couplings. This is possible since the costs are finite and either sign at $b$ is feasible with $c$ fixed. Both original minima remain strictly optimal.
With $b$ fixed at $s$, parity gives $\eta_d=sh\eta_e$. Thus $M^\alpha_s-M^\beta_s$ depends locally on $(J_e,J_d)$ only through $J_e+shJ_d$. The two linear forms for opposite $s$ are independent, so equality forces both functions to be locally constant. Yet for the original sign the derivative in $J_e$ is the difference of opposite bond products, a contradiction. Agreement propagates across every plaquette, hence throughout the half-plane.

\emph{The full-plane joint law.}
We detail the application of \cite[Thm.~2.10, p.~14]{ADNS10} to the limit $\mu^*$ in \cite[(24), p.~17]{ADNS10}.
For each finite connected $A\subset\Z^2$, the two arrays of $A$-data, together with all couplings outside $E(A)$, are jointly independent of $J_{E(A)}$.
Indeed, for the half-plane product given $J$ the conditional law of the two arrays depends only on the outside couplings by Lemma~\ref{lem:closure}(3).
On any fixed finite set of coordinates the same factorisation holds for all sufficiently large downward shifts, hence for the Ces\`aro limit, since the interior marginal is fixed.
This is property~3 of \cite[Lemma~2.4, pp.~7--8]{ADNS10} for the joint law.
Finitely many initial shifts have vanishing weight. The other properties pass separately for each array as in Lemma~\ref{lem:closure}.

Here is the rung argument of \cite[pp.~10--17]{NS01} in this setting.
Here a wall is a component of the dual edges where $\alpha_e\ne\beta_e$. The geometric part of the proof of Proposition~1(i)--(iii) there uses only translation invariance and the ground-state inequalities.
In particular distinct walls are disjoint doubly infinite simple paths. If there are several walls, take two adjacent ones $W_1,W_2$.
A rung is a finite simple dual path from $W_1$ to $W_2$ with no interior vertex on any wall and no wall edge. We identify edges with their duals.
For any translation-invariant property of rungs between them, the starting vertices on $W_1$ are almost surely absent or unbounded in both directions \cite[Lemma~1, pp.~15--16]{NS01}.
In particular no rung has negative energy $E_R=\sum_{e\in R}J_e\alpha_e$.
Otherwise, applying this fact with a fixed length bound and negative energy gives two disjoint negative rungs.
Closing them along the walls and adding the two ground-state inequalities cancels the wall contributions, a contradiction.

Write $F_b^\gamma$ for half the cost of reversing the bond product at $b$ in $\gamma=\alpha,\beta$.
By Lemma~\ref{lem:closure}(4) this is half the gap between the two constrained minima in any connected $A$ containing $b$, and is positive by (3) and atomlessness.
Almost surely on each wall some rational $t>0$ has $\min_\gamma F_b^\gamma>t$ on edges arbitrarily far in both directions.
Indeed, for each rational $t$ a last such edge would mark at most two edges per wall, hence only $O(n)$ in a square of side $n$, contradicting translation invariance if the mark occurs with positive probability.

Put $I=\inf_R E_R\ge0$ for this pair and choose a rung $R$ with $E_R<I+t$.
Bracket its start on $W_1$ by two such edges $b_1,b_2$.
Let $V$ be the finite component of $W_1$ after deleting these edges and $a$ the first edge of $R$.
Besides $b_1,b_2,a$, the dual edges leaving $V$ form a set $D$ of non-wall edges disjoint from $R$.
Use a connected $A$ containing the primal endpoints of all these edges.
For this finite-segment argument compare also the one-wall construction in \cite[Sections~5--6]{PeiRungs}. Keeping both $A$-arrays fixed, increase each $J_e\alpha_e$ for $e\in D$ by more than $t$ and decrease $J_a\alpha_a$ by $s\in(E_R-I,t)$.
The products on these edges are common to both states.
Any competitor changing the product at $a$ changes another edge leaving $V$, by summing even disagreement degrees over $V$. Indeed, extend the two assignments to primal spins arbitrarily off $A$. Their bond products disagree on an even number of edges of each plaquette, and edges internal to $V$ are counted twice.
If it changes a $b_i$ its original cost exceeds $2t$, and if it changes an edge of $D$ it pays an extra amount exceeding $2t$.
Thus the saving $2s$ cannot change either minimiser, and (4) keeps both entire states fixed.

If several walls occur with positive probability, we can fix the finite pattern and $t$ on a positive-probability event by countability.
Resampling $J_{D\cup\{a\}}$ independently, keeping the other couplings and both $A$-arrays, preserves the law of the couplings and these arrays by the joint independence just proved.
Given the original sample, the required open intervals have positive resampling probability by (L).
Afterwards, for some rational $q$ between $E_R-s$ and $I$, rungs of energy below $q$ exist but all must use $a$, since energies of rungs avoiding $a$ could only increase.
They have a single start on $W_1$, contradicting Lemma~1 of \cite{NS01} for the countably many such tests.
This verifies the connectedness conclusion for $\mu^*$ without assuming a product given $J$ in the limit.

\emph{The ADNS argument.}
Appendix~\ref{app:adns} checks, step by step, that the proof of \cite[Thm.~2.2]{ADNS10} on pp.~8--19 uses the boundary condition only through the horizontal invariance of $\mu^\#$, and otherwise only the structural properties, the product form of $\nu$, hypothesis (L), the free bottom of $\Hh$, and the tightness of excitation energies (Lemma~\ref{lem:four}(5)).
That proof therefore applies to $\mu^\#$ and shows that the $\alpha$- and $\beta$-GSPs coincide $\mu^\#$-almost surely.
Since $K'^\#_J$ is supported on $\alpha(J)$ \cite[Thm.~2.2]{ADNS10}, the GSP of $K^\#$ is $\alpha(J)$ almost surely.
\end{proof}

\section{Proofs of Theorems~\ref*{thm:hpA}--\ref*{thm:hpC}}\label{sec:hp-proofs}

\subsection{Antiperiodic sides}

\begin{proof}[Proof of Theorem~\ref{thm:hpA}]
Let $\mathcal S_n=\{w_0,\dots,w_{2n}\}$ be the wrap edges and let $T_n$ negate the couplings on $\mathcal S_n$.
Then $H^\AP_{n,J}=H^\Pe_{n,T_nJ}$, so the antiperiodic data at $J$ equal the periodic data at $T_nJ$ (in Definition~\ref{def:G} the wrap couplings belong to $\Phi$, so no set $A$ has a wrap edge in $E(A)$).
Since $\mu$ is symmetric, $T_nJ\overset{d}{=}J$, and $T_n$ fixes $J_e$ for $e\notin\mathcal S_n$.
Hence
\[
\big(J_{E(\Hh)\setminus\mathcal S_n},\fD^\AP_n(J)\big)=\big((T_nJ)_{E(\Hh)\setminus\mathcal S_n},\fD^\Pe_n(T_nJ)\big)\overset{d}{=}\big(J_{E(\Hh)\setminus\mathcal S_n},\fD^\Pe_n(J)\big).
\]
Every finite-dimensional distribution involves finitely many couplings, which for large $n$ are off $\mathcal S_n$; so the two sequences of excitation measures have the same finite-dimensional limits along every subsequence.
In particular the laws of $(J,\alpha^\AP_n)$ converge along the full sequence to the limit of the laws of $(J,\alpha^\Pe_n)$, which is $\nu(dJ)\delta_{\alpha(J)}(d\alpha)$ by \cite[Thms.~1.1, 2.2]{ADNS10}.
\end{proof}

\begin{remark}[A second route]\label{rem:route2}
The reduction to the periodic case can also be made without using the symmetry of $\mu$.
Place the antiperiodic seam between columns $s$ and $s+1$, i.e.\ replace $J_e$ by $\chi^s_eJ_e$, where $\chi^s_e=-1$ on the edges $\langle(s,y),(s+1,y)\rangle$ and $+1$ otherwise, and let $\tau=-1$ on column $s+1$ and $+1$ elsewhere.
Then $\tau_x\tau_y=-1$ exactly on the horizontal edges between columns $s,s+1$ and $s+1,s+2$, so $\chi^s_e\tau_x\tau_y=\chi^{s+1}_e$ and $H^{\AP,s}_J(\tau\sigma)=H^{\AP,s+1}_J(\sigma)$; together with the rotation $\vartheta$ of the cylinder, $H^{\AP,s+1}_{\vartheta J}(\vartheta\sigma)=H^{\AP,s}_J(\sigma)$.
Hence the law of the antiperiodic data is invariant under rotations on interior windows whose translates remain interior and that, together with those translates, avoid columns $s$ and $s+1$, every subsequential limit is $\theta$-invariant, and Lemma~\ref{lem:transfer} applies.
The reduction in this remark avoids the sign symmetry argument. Our application of the half-plane theorem still assumes (L).
\end{remark}

\subsection{Prescribed top}

\begin{proof}[Proof of Theorem~\ref{thm:hpB}]
With periodic sides and constant $\xi$ (hard-fixed or coupled from outside), the cylinder system with rotated couplings is the rotated system, since a constant top is rotation invariant; the coupling law is rotation invariant.
Take a cylinder event $G$ whose tested couplings, spin coordinates and constraint sets, together with their one-column translates, lie inside the box away from the two side columns and the top. Then $K^\#_n(G)=K^\#_n(\theta^{-1}G)$, so every subsequential limit is $\theta$-invariant.
The sequence is $\cG$-admissible: the boxes $\Lambda_n$ have sides at distance $n$ and top at height $2n$.
By Lemma~\ref{lem:transfer} every subsequential limit has GSP $\alpha(J)$, so the laws of $(J,\alpha_n)$ converge along the full sequence to $\nu(dJ)\delta_{\alpha(J)}(d\alpha)$.
For antiperiodic sides with constant $\xi$, negating the wrap couplings maps the system to the periodic one with the same top condition, and the argument in the proof of Theorem~\ref{thm:hpA} applies verbatim.
For a prescribed hard top put $\tau_{(x,2n)}=\xi_x$ and $\tau_v=1$ elsewhere. Send $\sigma_v$ to $\tau_v\sigma_v$ and $J_{uv}$ to $\tau_u\tau_vJ_{uv}$ on every cylinder edge, including the wrap edges. This preserves the energy with either side convention and maps the constraint to all plus. For an exterior top simply multiply each exterior vertical coupling by $\xi_x$. Conditional on the prescribed signs the coupling law is unchanged by symmetry. Every fixed observation of spins and couplings is unchanged for all large $n$, giving the same joint limit.
\end{proof}

\subsection{Averaging over translates}

\begin{proof}[Proof of Theorem~\ref{thm:hpC}]
(i) Let
\[
\bar K_n:=\frac{1}{2M_n+1}\sum_{|t|\le M_n}K^\#_{\Lambda_n+t,\Phi_{n,t}} .
\]
By \eqref{eq:K-covariance}, $\theta_*\bar K_n-\bar K_n=(2M_n+1)^{-1}(K^\#_{\Lambda_n+M_n+1,\Phi_{n,M_n+1}}-K^\#_{\Lambda_n-M_n,\Phi_{n,-M_n}})$, whose total variation is at most $2/(2M_n+1)$; so every subsequential limit of $(\bar K_n)$ is $\theta$-invariant.
The boxes $\Lambda_n+t$, $|t|\le M_n$, have sides at distance at least $r_n-M_n\to\infty$ from the origin and top at height $\ell_n\to\infty$, so $(\bar K_n)$ is $\cG$-admissible.
By Lemma~\ref{lem:transfer}, every subsequential limit has GSP $\alpha(J)$; that is, every subsequence of the laws of $(J,\alpha)$ under $\bar K_n$ has a further subsequence converging to the law of $(J,\alpha(J))$.
Lemma~\ref{lem:setwise} below gives $\bar K_n(\alpha|_U\neq\alpha(J)|_U)\to0$.
By \eqref{eq:K-covariance} the GSP of $\Lambda_n+t$ at $J$ is $\theta^t\alpha_n(\theta^{-t}J)$, and by Lemma~\ref{lem:covariance} $\alpha(J)=\theta^t\alpha(\theta^{-t}J)$; since $\theta^{-t}J\overset{d}{=}J$,
\[
\bar K_n\big(\alpha|_U\neq\alpha(J)|_U\big)=\frac{1}{2M_n+1}\sum_{|t|\le M_n}\Pp\big(\alpha_n|_{U-t}\neq\alpha(J)|_{U-t}\big),
\]
which is the average in (i) after the change $t\mapsto-t$.

(ii) Let $U_j=[-j,j]\times[0,j]$ and $f_n(t)=\sum_j2^{-j}\Pp(\alpha_n|_{U_j+t}\neq\alpha(J)|_{U_j+t})$.
By (i) and dominated convergence, the average of $f_n$ over $|t|\le M_n$ tends to $0$; choose $t_n$ minimising $f_n$ on $[-M_n,M_n]$.
Then $\Pp(\alpha_n|_{U_j+t_n}\neq\alpha(J)|_{U_j+t_n})\le2^jf_n(t_n)\to0$ for every $j$, and every finite $U$ lies in some $U_j$.

(iii) Let $K^F$ be the limit of the laws of $(J,\alpha_n)$ along $n_k$; by tightness we may assume, passing to a further subsequence, that the free excitation measures $K^\#_{\Lambda_{n_k}}$ converge to some $K^{\#F}$ whose ground-state marginal is $K^F$.
For $M\ge1$ let $\bar K_M=(2M+1)^{-1}\sum_{|t|\le M}\theta^t_*K^{\#F}$.
As in (i), $\E_{K^F}[(2M+1)^{-1}\#\{|t|\le M:\gamma|_{U+t}\neq\alpha(J)|_{U+t}\}]=\bar K_M(\alpha|_U\neq\alpha(J)|_U)$ by Lemma~\ref{lem:covariance}, and every subsequential limit of $(\bar K_M)$ is $\theta$-invariant.
By \eqref{eq:K-covariance}, $\theta^t_*K^{\#F}$ is the limit of $K^\#_{\Lambda_{n_k}+t}$, so for each $M$ we can choose $k(M)$ with $n_{k(M)}\ge2M$ such that $\bar K_M$ and $Q_M:=(2M+1)^{-1}\sum_{|t|\le M}K^\#_{\Lambda_{n_{k(M)}}+t}$ are within distance $1/M$ in a metric for weak convergence on the Polish space of configurations.
The sequence $(Q_M)$ is $\cG$-admissible (the sides of $\Lambda_{n_{k(M)}}+t$ are at distance at least $M$ from the origin), and $(\bar K_M)$ has the same subsequential limits.
Lemma~\ref{lem:transfer} and Lemma~\ref{lem:setwise} give $\bar K_M(\alpha|_U\neq\alpha(J)|_U)\to0$.
\end{proof}

\section{Windows and the wall}\label{sec:windows}

\begin{lemma}[From joint laws to windows]\label{lem:setwise}
Let $P_n$ be probability measures on pairs $(J,\alpha)$, $J\in\R^{E(\Hh)}$, $\alpha\in\tS_\Hh$, whose $J$-marginal is $\nu$, and suppose that every subsequence has a further subsequence along which the finite-dimensional distributions of $P_n$ converge to those of the law of $(J,\alpha(J))$, $J\sim\nu$.
Then $P_n(\alpha|_U\neq\alpha(J)|_U)\to0$ for every finite $U\subset\Hh$.
\end{lemma}

\begin{proof}
It suffices to prove the convergence along a subsequence of the given kind.
Fix $\varepsilon>0$.
By L\'evy's upward theorem, $\Pp(\alpha(J)|_U=s\mid J_{E'})\to\1\{\alpha(J)|_U=s\}$ almost surely as the finite set $E'\subset E(\Hh)$ increases to $E(\Hh)$, so there are a finite $E'$ and a measurable $f:\R^{E'}\to\tS_U$ with $\Pp(f(J_{E'})\neq\alpha(J)|_U)<\varepsilon$.
For each $s\in\tS_U$, $P_n(J_{E'}\in\cdot\,,\alpha|_U=s)$ has a density $\rho^s_n\in[0,1]$ with respect to $\mu^{\otimes E'}$, and so does the limit, with density $\rho^s$.
Weak convergence gives $\int\phi\rho^s_n\,d\mu^{\otimes E'}\to\int\phi\rho^s\,d\mu^{\otimes E'}$ for bounded continuous $\phi$, and since these are dense in $L^1(\mu^{\otimes E'})$ and $0\le\rho^s_n\le1$, also for every bounded measurable $\phi$.
With $\phi=\1\{f=s\}$ this gives $P_n(\alpha|_U\neq f(J_{E'}))\to\Pp(\alpha(J)|_U\neq f(J_{E'}))<\varepsilon$, and therefore
$\limsup_nP_n(\alpha|_U\neq\alpha(J)|_U)\le\limsup_nP_n(\alpha|_U\neq f(J_{E'}))+\varepsilon\le2\varepsilon$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:hpD}]
(i) By ADNS (periodic sides), Theorem~\ref{thm:hpA} (antiperiodic sides) and Theorem~\ref{thm:hpB} (prescribed tops), the laws of $(J,\alpha_n)$ converge along the full sequence to the law of $(J,\alpha(J))$; apply Lemma~\ref{lem:setwise}.

(ii) Let $\varepsilon>0$, and choose $E'$ and $f$ as in the proof of Lemma~\ref{lem:setwise}.
For $t\in\Z$ let $f_t(J):=\theta^t[f((\theta^{-t}J)_{E'})]$, a function of $J_{E'+t}$ with values in $\tS_{U+t}$; by Lemma~\ref{lem:covariance} and the invariance of $\nu$, $\Pp(f_t(J)\neq\alpha(J)|_{U+t})=\Pp(f(J_{E'})\neq\alpha(J)|_U)<\varepsilon$.
For the periodic sides and the constant tops the law of the system is invariant under rotations of the cylinder, so if $E'\cup U$ and $(E'\cup U)+t$ lie in the box away from the wrap edges and the top layer, then $\Pp(\alpha_n|_{U+t}\neq f_t(J))=\Pp(\alpha_n|_U\neq f(J_{E'}))$; for antiperiodic sides the same holds because, by the proof of Theorem~\ref{thm:hpA}, the joint law of the couplings off the wrap edges and the GSP is the periodic one. For prescribed tops the same equality follows by the preceding change of signs, since all these observations are below the modified bonds for large $n$.
By (i), $\Pp(\alpha_n|_U\neq f(J_{E'}))\le\Pp(\alpha_n|_U\neq\alpha(J)|_U)+\varepsilon\le2\varepsilon$ for $n\ge N$.
Hence $\Pp(\alpha_n|_{U+t}\neq\alpha(J)|_{U+t})\le3\varepsilon$ for $n\ge N$ and all such $t$, which gives (ii) after reducing the tolerance by a factor of three and taking $C$ exceeding the horizontal extent of $E'\cup U$ plus one (and $N$ large enough that $E'\cup U$ lies below the top layer).

(iii) By (ii), for $n\ge N$ the expected count is at most $3\varepsilon(2n+1)$ plus the number of $t$ with $U+t$ within distance $C$ of the seam, which is $O(C)$; hence $\limsup_n n^{-1}\E\#\le6\varepsilon$ for every $\varepsilon$.
For free sides and free top, apply Theorem~\ref{thm:hpC}(i) with $r_n=n$, $\ell_n=2n$ and $M_n=n-\lceil\sqrt n\rceil$: the translates with $|t|\le M_n$ contribute $o(n)$, and the remaining $t$ number $O(\sqrt n)$.
\end{proof}

\begin{lemma}[The cylinder wall does not depend on the seam]\label{lem:cyl-gauge}
Place the antiperiodic seam of $\Lambda_n$ between any two adjacent columns of the cylinder, and score satisfaction against the system's own couplings.
Then the antiperiodic satisfaction pattern, and hence $\cW_n$, does not depend on the position of the seam.
Almost surely, with $\vartheta$ the rotation of the cylinder by one column, $\cW_n(\vartheta J)=\vartheta\,\cW_n(J)$, and the law of $\cW_n$ is invariant under $\vartheta$.
\end{lemma}

\begin{proof}
By Remark~\ref{rem:route2}, moving the seam by one column corresponds to the gauge transformation $\tau$ (flipping column $s+1$), which satisfies $J^{\AP,s+1}_e(\tau\sigma)_e=J^{\AP,s}_e\sigma_e$ for every cylinder edge $e$; top and bottom are free, so no other term changes.
Hence the minimisers correspond under $\tau$ and the satisfaction patterns agree.
The periodic system is rotation covariant, and the antiperiodic system at $\vartheta J$ is the rotation of the antiperiodic system at $J$ with the seam moved by one column; with seam independence this gives $\cW_n(\vartheta J)=\vartheta\cW_n(J)$.
The cylinder couplings are i.i.d., so $\vartheta J\overset{d}{=}J$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:hpE}]
(1) Let $e$ be an edge of $E(\Lambda_n)$, i.e.\ not a wrap edge, with endpoint set $V_e$.
On $e$ the two systems have the same coupling, so $e\in\cW_n$ if and only if $(\alpha^\Pe_n)_e\neq(\alpha^\AP_n)_e$, which requires $\alpha^\Pe_n|_{V_e}\neq\alpha(J)|_{V_e}$ or $\alpha^\AP_n|_{V_e}\neq\alpha(J)|_{V_e}$.
For a fixed finite $F\subset E(\Hh)$, eventually $F\subset E(\Lambda_n)$, and the union bound with Corollary~\ref{cor:hpD}(i) gives $\Pp(\cW_n\cap F\neq\emptyset)\to0$.
By Lemma~\ref{lem:cyl-gauge}, $\Pp(\cW_n\cap\vartheta^tF\neq\emptyset)=\Pp(\cW_n\cap F\neq\emptyset)$ for every rotation $\vartheta^t$, which gives uniformity over translates.

(2) By Lemma~\ref{lem:cyl-gauge}, $\Pp(e\in\cW_n)$ is the same for all edges of a row $R_k$ (or $R'_k$), so $\E|\cW_n\cap R_k|=(2n+1)p_n(k)$, and $p_n(k)\to0$ for fixed $k$ by (1).

(3) Let $J$ have no zero coupling.
The row cycle $R_k$ contains exactly one wrap edge, and $\prod_{e\in R_k}\sigma_e=1$ for every configuration, so
\[
\prod_{e\in R_k}s^\Pe_es^\AP_e=\prod_{e\in R_k}\sgn(J_e)\sgn(J^\AP_e)=-1,
\]
where $s^\Pe_e=\sgn(J_e(\alpha^\Pe_n)_e)$ and $s^\AP_e=\sgn(J^\AP_e(\alpha^\AP_n)_e)$; hence $|\cW_n\cap R_k|$ is odd, and $p_n(k)=\E|\cW_n\cap R_k|/(2n+1)\ge1/(2n+1)$.
For the dual path, embed the cylinder in the plane as an annulus, whose faces are the unit plaquettes (including those across the wrap), the bottom face (bounded by $R_0$) and the top face (bounded by $R_{2n}$).
Each plaquette contains either no wrap edge or two, so the same computation gives an even number of edges of $\cW_n$ on its boundary, while the bottom and top faces have an odd number.
In the dual graph, $\cW_n$ is thus a set of dual edges in which every plaquette has even degree and the bottom and top faces have odd degree; by the handshake lemma, the component of the bottom face contains another vertex of odd degree, which can only be the top face, and so $\cW_n$ contains a dual path between them.

(4) For each $m$, $\max_{k\le m}\max(p_n(k),p'_n(k))\to0$ by (2), where $p'_n(k)$ is the probability for $R'_k$.
Choose $N_1<N_2<\cdots$ such that this maximum is at most $1/m$ for $n\ge N_m$, and set $k_n=m$ for $N_m\le n<N_{m+1}$.
\end{proof}

\section{What the results do not give}\label{sec:open}

\emph{Part I.}
\begin{itemize}[nosep]
\item No lower bound on $\Var D_L$: the question raised at the end of \cite[\S9, p.~17]{WZC26} is untouched on that side.
\item Theorem~\ref{thm:B} constrains only subsequences along which the variance bound is saturated, and it produces a coupling of the periodic and antiperiodic metastates, not independent draws; the results of \cite{NS01} on independent draws do not apply to it directly.
\item In $d=2$, Theorem~\ref{thm:B} shows that a lower bound $\Var D_L\ge cL$ along a subsequence would force incongruent pairs in a coupling of the two metastates.
Newman and Stein state that, for continuous symmetric couplings with all moments finite \cite[p.~3]{NS26}, every two-dimensional periodic ground metastate is supported on a single ground-state pair \cite[Thm.~6.3, p.~33]{NS26}.
For such couplings, since the $(J,s')$-marginal of any limit in Theorem~\ref{thm:B} has the same law as its $(J,s)$-marginal (move the seam away from a given window by Lemma~\ref{lem:gauge}(a) and use the symmetry of $\mu$), this would make every such limit diagonal and give $\Var D_L=o(L)$.
We do not use \cite{NS26}; with \cite[Thm.~1, p.~4]{NS01} alone, the scenario of a single positive-density domain wall is not excluded.
\item Theorem~\ref{thm:C} concerns the signed field $\Delta$, not the overlap of the walls $W(J)$ and $W(J_T)$.
\end{itemize}

\emph{Part II.}
\begin{itemize}[nosep]
\item Free sides at a fixed position (for instance the centred free box) are not covered: the transfer lemma needs horizontal invariance, which these boxes do not have, and Theorem~\ref{thm:hpC} cannot exclude a single, zero-density wall induced by the boundary that passes through a fixed window.
\item Corollary~\ref{cor:hpE} gives no rate; whether $\E|\cW_n\cap R_k|$ stays bounded for fixed $k$ is open.
\item Rows at heights proportional to $n$ are not covered, nor are boundary conditions with a non-free bottom.
\item We have not treated laws with gaps in their support in Part~II.
\end{itemize}

\appendix

\section{Where the proof of ADNS uses the boundary condition}\label{app:adns}

The table lists the steps of the proof of \cite[Thm.~2.2]{ADNS10} (page numbers of arXiv v1) and what each step uses.
We write $\mu^{\mathrm A}$ for the joint measure of \cite[eq.~(18)]{ADNS10} (denoted $\mu$ there), replaced in Lemma~\ref{lem:transfer} by $\mu^\#$, and $\mu^*$ for the vertically averaged measure of \cite[\S3.2]{ADNS10}.

{\small
\renewcommand{\arraystretch}{1.2}
\begin{xltabular}{\textwidth}{@{}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{4.2cm}@{}}
\toprule
ADNS step & What it uses & Boundary-specific? \\
\midrule
\endfirsthead
\toprule
ADNS step & What it uses & Boundary-specific? \\
\midrule
\endhead
\midrule
\endfoot
\bottomrule
\endlastfoot
p.~3, flip symmetry of (2) & periodic and free conditions are flip invariant & no: with a fixed top, minimise over both representatives (Def.~\ref{def:excitation}) \\
p.~3, (3)$\Leftrightarrow$(4) & the free bottom of $\Hh$ & no: kept in all of $\cG$ \\
pp.~5--7, Def.~2.1, (8), Lemma~2.4 & compactness; properties 1--4 & no (Lemmas~\ref{lem:four}, \ref{lem:closure}) \\
pp.~8--13, Props.~2.5--2.7 and Cor.~2.9 & properties 1--4, product $\nu$ and full support & no, by the plaquette argument in Lemma~\ref{lem:transfer} \\
p.~14, Thm.~2.10 & translation invariance and joint independence of the two arrays from the interior bonds & no, as checked in the proof of Lemma~\ref{lem:transfer} \\
Thm.~2.10, finite coupling changes & full support and the constrained energy gaps & no, by the parity argument in Lemma~\ref{lem:transfer} \\
p.~14, Lemma~3.1 & horizontal invariance of $\mu^{\mathrm A}$ & only via the p.~15 invariance \\
p.~15, invariance of $\mu^{\mathrm A}$ ``because of our choice of boundary conditions'' & --- & yes, the only step; supplied by the invariance hypothesis of Lemma~\ref{lem:transfer} \\
p.~15, Prop.~3.3 & plaquette propagation, Lemma~3.1, (4) in its dual-path form (3) & no \\
pp.~15--16, Prop.~3.4 & subadditivity from invariance; (21)--(22) are geometric & only via the p.~15 invariance \\
p.~17, (24), tightness of $\mu^*(k)$ & bounds on excitation energies & no: Lemma~\ref{lem:four}(5) allows $A$ to touch the bottom \\
pp.~17--18, Prop.~3.5 & vertical Ces\`aro average; horizontal invariance inherited from $\mu^{\mathrm A}$ & only via the p.~15 invariance \\
pp.~18--19, proof of Thm.~2.2 & $\mu^{\mathrm A}$ is built from finite-volume measures with properties 1--4 & no (Lemmas~\ref{lem:four}, \ref{lem:closure}) \\
\end{xltabular}}


\begin{thebibliography}{ADNS10}
\raggedright

\bibitem[AD14]{AD14}
L.-P.~Arguin and M.~Damron,
On the number of ground states of the Edwards--Anderson spin glass model,
\emph{Ann.\ Inst.\ Henri Poincar\'e Probab.\ Stat.} \textbf{50} (2014), no.~1, 28--62.
\href{https://doi.org/10.1214/12-AIHP499}{doi:10.1214/12-AIHP499};
\href{https://arxiv.org/abs/1110.6913}{arXiv:1110.6913}.

\bibitem[ADNS10]{ADNS10}
L.-P.~Arguin, M.~Damron, C.~M.~Newman and D.~L.~Stein,
Uniqueness of ground states for short-range spin glasses in the half-plane,
\emph{Comm.\ Math.\ Phys.} \textbf{300} (2010), no.~3, 641--657.
\href{https://doi.org/10.1007/s00220-010-1130-8}{doi:10.1007/s00220-010-1130-8};
\href{https://arxiv.org/abs/0911.4201v1}{arXiv:0911.4201v1} (page numbers refer to this version).

\bibitem[ANS19]{ANS19}
L.-P.~Arguin, C.~M.~Newman and D.~L.~Stein,
A relation between disorder chaos and incongruent states in spin glasses on $\mathbb Z^d$,
\emph{Comm.\ Math.\ Phys.} \textbf{367} (2019), no.~3, 1019--1043.
\href{https://doi.org/10.1007/s00220-019-03418-3}{doi:10.1007/s00220-019-03418-3};
\href{https://arxiv.org/abs/1803.02308v3}{arXiv:1803.02308v3} (page numbers refer to this version).

\bibitem[AW90]{AW90}
M.~Aizenman and J.~Wehr,
Rounding effects of quenched randomness on first-order phase transitions,
\emph{Comm.\ Math.\ Phys.} \textbf{130} (1990), no.~3, 489--528.
\href{https://doi.org/10.1007/BF02096933}{doi:10.1007/BF02096933}.

\bibitem[BLM13]{BLM13}
S.~Boucheron, G.~Lugosi and P.~Massart,
\emph{Concentration Inequalities: A Nonasymptotic Theory of Independence},
Oxford University Press, Oxford, 2013.
\href{https://doi.org/10.1093/acprof:oso/9780199535255.001.0001}{doi:10.1093/acprof:oso/9780199535255.001.0001}.

\bibitem[Cha09]{Cha09}
S.~Chatterjee,
Disorder chaos and multiple valleys in spin glasses,
preprint (2009),
\href{https://arxiv.org/abs/0907.3381v4}{arXiv:0907.3381v4} (page numbers refer to this version).

\bibitem[CWZ26]{CWZ26}
M.~Chueng, H.~Wang and K.~Zhu,
Boundary free energies, quenched mixing, and Gibbs-state selection in disordered Ising models,
preprint (2026),
\href{https://arxiv.org/abs/2608.24261v1}{arXiv:2608.24261v1} (page numbers refer to this version).

\bibitem[CGG09]{CGG09}
P.~Contucci, C.~Giardin\`a and C.~Giberti,
Interaction-flip identities in spin glasses,
\emph{J.\ Stat.\ Phys.} \textbf{135} (2009), no.~5--6, 1181--1203.
\href{https://doi.org/10.1007/s10955-009-9706-4}{doi:10.1007/s10955-009-9706-4};
\href{https://arxiv.org/abs/0811.2472}{arXiv:0811.2472}.

\bibitem[EA75]{EA75}
S.~F.~Edwards and P.~W.~Anderson,
Theory of spin glasses,
\emph{J.\ Phys.\ F: Met.\ Phys.} \textbf{5} (1975), no.~5, 965--974.
\href{https://doi.org/10.1088/0305-4608/5/5/017}{doi:10.1088/0305-4608/5/5/017}.

\bibitem[ES81]{ES81}
B.~Efron and C.~Stein,
The jackknife estimate of variance,
\emph{Ann.\ Statist.} \textbf{9} (1981), no.~3, 586--596.
\href{https://doi.org/10.1214/aos/1176345462}{doi:10.1214/aos/1176345462}.

\bibitem[FH88]{FH88}
D.~S.~Fisher and D.~A.~Huse,
Equilibrium behavior of the spin-glass ordered phase,
\emph{Phys.\ Rev.\ B} \textbf{38} (1988), 386--411.
\href{https://doi.org/10.1103/PhysRevB.38.386}{doi:10.1103/PhysRevB.38.386}.

\bibitem[Kes93]{Kes93}
H.~Kesten,
On the speed of convergence in first-passage percolation,
\emph{Ann.\ Appl.\ Probab.} \textbf{3} (1993), no.~2, 296--338.
\href{https://doi.org/10.1214/aoap/1177005426}{doi:10.1214/aoap/1177005426}.

\bibitem[Kre85]{Kre85}
U.~Krengel,
\emph{Ergodic Theorems},
de Gruyter Studies in Mathematics~6, Walter de Gruyter, Berlin, 1985.
\href{https://doi.org/10.1515/9783110844641}{doi:10.1515/9783110844641}.

\bibitem[New97]{New97}
C.~M.~Newman,
\emph{Topics in Disordered Systems},
Lectures in Mathematics ETH Z\"urich, Birkh\"auser, Basel, 1997.
\href{https://doi.org/10.1007/978-3-0348-8912-4}{doi:10.1007/978-3-0348-8912-4}.

\bibitem[NS98]{NS98}
C.~M.~Newman and D.~L.~Stein,
Simplicity of state and overlap structure in finite-volume realistic spin glasses,
\emph{Phys.\ Rev.\ E} \textbf{57} (1998), no.~2, 1356--1366.
\href{https://doi.org/10.1103/PhysRevE.57.1356}{doi:10.1103/PhysRevE.57.1356};
\href{https://arxiv.org/abs/cond-mat/9711010v1}{arXiv:cond-mat/9711010v1}.

\bibitem[NS01]{NS01}
C.~M.~Newman and D.~L.~Stein,
Are there incongruent ground states in 2D Edwards--Anderson spin glasses?
\emph{Comm.\ Math.\ Phys.} \textbf{224} (2001), no.~1, 205--218.
\href{https://doi.org/10.1007/PL00005586}{doi:10.1007/PL00005586};
\href{https://arxiv.org/abs/cond-mat/0103395v2}{arXiv:cond-mat/0103395v2} (page numbers refer to this version).

\bibitem[NS26]{NS26}
C.~M.~Newman and D.~L.~Stein,

Ground state excitations and energy fluctuations in short-range spin glasses,
\emph{J.\ Stat.\ Phys.} \textbf{193} (2026), no.~6, Paper No.~70.
\href{https://doi.org/10.1007/s10955-026-03631-0}{doi:10.1007/s10955-026-03631-0};
\href{https://arxiv.org/abs/2510.27507v2}{arXiv:2510.27507v2} (page numbers refer to this version).

\bibitem[Ste14]{Ste14}
D.~L.~Stein,
Frustration and fluctuations in systems with quenched disorder,
preprint (2014),
\href{https://arxiv.org/abs/1406.0816v3}{arXiv:1406.0816v3} (page numbers refer to this version).

\bibitem[WZC26]{WZC26}
H.~Wang, K.~Zhu and M.~Chueng,
Boundary free energies in disordered Ising models,
preprint (2026),
\href{https://arxiv.org/abs/2607.18326v1}{arXiv:2607.18326v1}.

\bibitem[Pei26]{PeiRungs}
Y.~R. Pei.
\emph{Pseudo-rungs on a single domain wall, and other results on two-dimensional Edwards--Anderson ground states}.
Zenodo preprint, 2026. \href{https://doi.org/10.5281/zenodo.24178492}{doi:10.5281/zenodo.24178492}.
\end{thebibliography}
\end{document}